\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Kobayashi's Vanishing Conjecture and Finite Jet Interpolation},pdfauthor={Sayed Barez}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}

\newcommand{\T}{{\partial\mathbb D}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\la}{\lambda}
\newcommand{\dd}{\,d\nu}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{\mathcal H}
\newcommand{\bdel}{\bar\partial}
\newcommand{\A}{\mathcal A}
\newcommand{\Q}{\mathcal Q}
\allowdisplaybreaks[1]
\title{\LARGE Kobayashi's Vanishing Conjecture\\[3pt]and Finite Jet Interpolation}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that the Kobayashi pseudodistance vanishes on every connected compact Kähler manifold with zero real first Chern class. More generally, on a compact Kähler manifold or effective Kähler orbifold with nef log anticanonical class, holomorphic discs in the complement of the boundary interpolate finite jets at any finite set of interior points. The disc can extend past any prescribed finite radius. In root charts this allows prescribed ramification and gives vanishing for both divisible and minimum contact orders. We also prove vanishing on total spaces of proper Kähler fibrations with semiample anticanonical general fibers under a divisorial multiplicity condition. The proof combines projection onto a finite Blaschke model space, variations on the holomorphic frame manifold and a boundary estimate for sections with prescribed negative Fourier modes.
\end{abstract}

\section*{Introduction}

A single analytic disc joining two points gives an upper bound for their Kobayashi pseudodistance. The
size of this bound is determined by the separation of the two preimages in the disc. We show that the
preimages can be placed arbitrarily close together while fixing the two images. In fact one can
prescribe all the source points in advance and impose finitely many derivatives at each of them.

\begin{theorem}\label{th:vanish}
Let $X$ be a connected compact Kähler manifold with $c_1(X)=0$ in $H^2(X,\mathbb R)$. Then
\[
                d_X(x,y)=0\qquad(x,y\in X).
\]
The Lempert function vanishes on $X\times X$, and the Kobayashi--Royden pseudometric vanishes on every
tangent vector at every point of $X$.
\end{theorem}

The distance assertion is Kobayashi's vanishing conjecture in the formulation of Kamenova, Lu and
Verbitsky \cite{KLV}. Their work uses the geometry of hyperkähler manifolds and the action of the
mapping class group on complex structures. Our argument varies holomorphic discs in a fixed complex
manifold. We use the same argument for targets with nef anticanonical bundle and, with complete metrics,
for open targets.

\begin{theorem}[Finite jet interpolation]\label{th:jets}
Let $\bar X$ be a connected compact Kähler manifold, let $E$ be a reduced simple normal crossings
divisor, possibly empty, and suppose that $-(K_{\bar X}+E)$ is nef. Let $Y$ be a connected unramified
covering of $X=\bar X\setminus E$, including the identity covering. Let $Z\subset Y$ be a closed
analytic subset of codimension at least two, possibly empty.

Fix a bounded open disc $\Omega\subset\C$, distinct points $u_1,\ldots,u_q$ in $\Omega$, positive
integers $d_i$ and holomorphic germs $F_i$ at $u_i$ with values in $Y\setminus Z$. There are a
neighborhood $U$ of $\overline\Omega$ and a holomorphic map $F\colon U\to Y\setminus Z$ with
\[
           j_{u_i}^{d_i-1}F=j_{u_i}^{d_i-1}F_i
           \qquad (1\le i\le q).
\]
In particular, the three vanishing statements of Theorem~\ref{th:vanish} hold on $Y\setminus Z$.
\end{theorem}

Here and below, equality of jets of order $d_i-1$ means equality of the Taylor coefficients of degrees
zero through $d_i-1$ in a target chart. Nefness means that for each $\eps>0$ the first Chern class has a
smooth representative bounded below by $-\eps h_0$ for a fixed Kähler form $h_0$. The domain in
Theorem~\ref{th:jets} may have arbitrarily large finite radius. The maps for different radii need not
agree. No passage to a single entire map is used.

Theorem~\ref{th:orb} in Section~\ref{sec:orb} gives finite interpolation on effective Kähler orbifolds. In the root construction
of Section~\ref{sec:root}, a zero of order $a$ in a root coordinate produces contact of order $ma$ with
a divisor of index $m$. We can prescribe several such contacts at the same point.

In Section~\ref{sec:fib}, Theorem~\ref{th:fibration} uses these discs on the base of a proper holomorphic map. For vanishing of
the distance it suffices to have one suitable component over each prime divisor. To prescribe jets at
critical points we give a stronger condition on the whole pullback divisor. No nefness condition on the
anticanonical bundle of the total space is needed. These results address the fibration question in
Campana \cite[Conjecture 12.15 and Remark 12.16]{Cam} for the pairs and maps specified below.

\subsection*{Outline of the proof}

Start with a holomorphic map $f_*$ defined past the closed unit disc and marked points $b_i$ in its
interior. We move $b_i$ to $b_i/\la$ and prescribe at the new marks the jets of $z\mapsto f_*(\la z)$.
To make $|\la|$ large we maximize
\[
              |\la|^{2m}-c\A(f)-\delta\Q(f)
\]
with an upper bound on $|\la|$. Here $\A$ is area and $\Q$ is a Green energy that prevents concentration
in the interior. Our estimates for disc variations build on Li, Sun, Wang and Zhou \cite{LSWZ} and Qin
and Tian \cite{QT}.

The obstruction to an interior maximum comes from two different orders of growth in $m$. Radial
contraction costs order $m$, whereas the complex Hessian of the reward grows as $m^2$. The radial
derivative need not generate a variation of the whole disc. We replace it by its orthogonal projection
onto the model space of the Blaschke product whose zeros encode the marked jets. This retains the
linearized constraints, with a norm bound independent of the separation of the marks. Multiplying the
other variations by the same Blaschke product fixes every jet and bounds the negative contributions to
the trace of the Hessian.

Sections~\ref{sec:1}--\ref{sec:7} give the extension argument. Section~\ref{sec:8} treats arbitrary
source coordinates, coverings and avoidance. Theorem~\ref{th:area} in Section~\ref{sec:9} gives a polynomial area bound whose
exponent is linear in the total jet length for a fixed metric of nonnegative Ricci curvature.
Sections~\ref{sec:10}--\ref{sec:13} treat the divisor, and Section~\ref{sec:14} deduces the vanishing
statements.

The two extensions use different features of the argument. At a branch value, differentiation on the
quotient can lose tangent directions. We use the solder form on a smooth frame manifold to recover all
the variations in a uniformizing chart. For sections of a fibration the projection must remain fixed
along the entire disc. This imposes an infinite sequence of Fourier constraints.
Theorem~\ref{th:section} in the appendix solves this problem using an extremal $L^p$ approximation and a
trace bound for the vertical connection.

\section{Two energies and compactness}\label{sec:1}
For Sections~\ref{sec:1}--\ref{sec:9} let $X$ be a connected compact Kähler manifold of complex
dimension $n>0$. The zero-dimensional case is immediate. Fix a Kähler metric $h$. For a holomorphic map
$f\colon\D\to X$ from the unit disc use normalized area $d\nu=dx\,dy/\pi$, where $z=x+iy$, and write
$D=\partial_z\partial_{\bar z}=\tfrac14\Delta$. In a local Kähler potential $p$ we have $h_{i\bar
j}=\partial_i\partial_{\bar j}p$. Define
\[
 a_f=|f'|_h^2,\quad \A(f)=\int_\D a_f\dd,\quad
 \Q(f)=\int_{\D^2}G(z,w)a_f(z)a_f(w)\dd(z)\dd(w),
\]
where \(G(z,w)=\log|(1-z\bar w)/(z-w)|^2\). The positive Green operator \(G\) inverts \(-D\) with zero
boundary values. We allow either energy to be infinite. Throughout, $\av_{\T}$ denotes the average with
respect to normalized arclength.

\begin{lem}\label{lem:compact}
For a fixed $h$, every sequence of holomorphic discs with bounded $\A$ and $\Q$ admits a subsequence
converging smoothly on compact subdiscs. Both energies are lower semicontinuous for this convergence.
\end{lem}
\begin{proof}
On the square of a radius-\(r\) ball in a fixed compact subdisc the kernel is at least \(\log(c/r^2)\)
for some \(c>0\). Thus the area on such balls tends uniformly to zero with \(r\). More explicitly, if
$\Q(f)\le M$ then
\[
 \int_{B_r} a_f\dd\ \le\ \sqrt{M/\log(c/r^2)}
\]
for all sufficiently small $r$.

There are \(a_0,C>0\) such that on any source ball of radius \(s\) and area \(a<a_0\), one has
\begin{equation}\label{eq:1}
|f'(\text{center})|^2\le C a/s^2 .
\end{equation}
Rescale to \(s=1\). There is a uniform derivative bound on the half disc for sufficiently small areas.
Otherwise take maps with areas tending to zero and derivatives unbounded there. Maximize
\((3/4-|z|)|f'(z)|\) on the closed three-quarter disc and rescale about a maximizer by the inverse speed
there. The new maps have derivative one at zero and derivative bounded by two on discs of radii tending
to infinity. A fixed small disc maps into a common coordinate chart after subselection. The mean
inequality for its coordinate derivatives contradicts vanishing area. With the uniform half-disc bound
established, the same chart and mean argument on a fixed smaller disc gives \eqref{eq:1}. This proves
compactness by equicontinuity and holomorphic convergence in charts. Both energies are lower
semicontinuous by Fatou's lemma.
\end{proof}

\begin{lem}[Boundary regularity]\label{lem:bound} Write \(f_r(z)=f(rz)\). If
\begin{equation}\label{eq:2}
\A(f)-\A(f_r)=O(1-r) \quad(r\uparrow1),
\end{equation}
then $f$ extends continuously to $\overline\D$ and the boundary trace is in $W^{1,2}$.
\end{lem}
\begin{proof}
The ball of radius $(1-|z|)/2$ about $z$ is contained in the annulus with inner radius $1-3(1-|z|)/2$.
By \eqref{eq:2} its area is $O(1-|z|)$. Thus \eqref{eq:1} on balls of radius \((1-|z|)/2\) gives
\(|f'(z)|=O((1-|z|)^{-1/2})\) near the circle. Radial integration gives a continuous extension to the
closed disc. By averaging the tail there are circles tending to the boundary with bounded mean squared
speed. In a fixed smooth Euclidean embedding the restrictions converge uniformly and have bounded
\(W^{1,2}\) norm on those circles. Thus the boundary trace belongs to \(W^{1,2}\).
\end{proof}

\paragraph{Contraction.} Both energies decrease weakly under \(f\mapsto f_r\). For \(\Q\), change
variables to the smaller disc and use that its Dirichlet Green kernel is no larger there, by the maximum
principle. All these estimates apply to projected maps into a compact target, whether or not the target
contains rational curves.

\section{Boundary frames and holomorphic variations}\label{sec:2}
The construction follows Qin and Tian \cite[Lemmas 3.3--3.4]{QT}. Let $f$ satisfy \eqref{eq:2}.
Lemma~\ref{lem:bound} allows us to apply Forstneri\v{c}'s graph neighborhood theorem \cite[Theorem
1.2]{For} to the section $z\mapsto(z,f(z))$ of $\C\times X\to\C$. A neighborhood of the closed graph has
holomorphic fiber coordinates $s=\phi_z(y)$ with inverse $y=\psi_z(s)$. Indeed the unit disc has smooth
strongly pseudoconvex boundary and the resulting holomorphic vector bundle is trivial on a slightly
larger disc by the Oka--Grauert principle. Put $s(z)=\phi_z(f(z))$ and let $H$ be the metric matrix for
$d_s\psi_z$ along this graph. Its boundary values are uniformly positive, bounded and of class
$W^{1,2}$.

\begin{lem}\label{lem:frame}
There is a holomorphic matrix $U$ on $\D$, continuous and invertible on $\overline\D$, with $W^{1,2}$
boundary values and $U^*HU=I_n$ on $\T$.
\end{lem}
\begin{proof}
Give the vector Hardy space \(H^2(\D,\C^n)\) the equivalent boundary inner product using \(H\) and
normalized arclength. Take as columns of \(U\) an orthonormal basis of the orthogonal complement of
\(zH^2\), of dimension \(n\) by evaluation at zero. All nonnegative shifts of these columns are
orthonormal by shift isometry. Their span is dense since \(\bigcap_{j\ge0} z^j H^2=0\). Fourier
uniqueness gives \(U^*HU=I\) almost everywhere, hence \(U\) is bounded on the boundary. Interior
invertibility follows from continuity of evaluation and density of the span, which otherwise would miss
some constant vectors at a point.

The boundary Fourier modes of \(HU\) are nonpositive. With \(+\) denoting rotation by \(\tau\) and
\(\delta\) denoting its difference from the identity, \(\delta U\) has strictly positive modes. Thus
\[
 0=\int_\T \tr((\delta U)^*\delta(HU))
   =\int_\T\tr((\delta U)^*H\delta U+(\delta U)^*(\delta H)U_+).
\]
Hence \(\|\delta U\|_2\le C\|\delta H\|_2=O(|\tau|)\). This gives \(W^{1,2}\) boundary values and
continuous extension with the required identity everywhere on the circle.
\end{proof}

By Lemma~\ref{lem:frame} we may put \(B(z)=d_s\psi_z(s(z))U(z)\). This is a holomorphic frame for
\(f^*TX\), unitary on the boundary. For any finite collection of vector functions \(w_j\) holomorphic
past the circle, the formula
\begin{equation}\label{eq:3}
f_t(z)=\psi_z\left(s(z)+U(z)\sum_j t_j w_j(z)\right)
\end{equation}
defines a jointly holomorphic variation for all sufficiently small complex parameters. Compactness of
the closed graph gives a common parameter ball.

The entries of \(s,U\) have first derivatives in Hardy \(H^2\) by their boundary regularity, hence in
area \(L^4\). Indeed for \(a=\sum a_jz^j\), Cauchy--Schwarz in each coefficient of \(a^2\) gives
\(\int_\D|a|^4\dd\le(\sum |a_j|^2)^2\). Formula \eqref{eq:3} is therefore \(C^2\) in parameters into
\(W^{1,4}\) in local charts, by the product rule on a finite cover.

\section{A boundary estimate for the Green energy}\label{sec:3}
For a one-parameter variation as in \eqref{eq:3}, write \(V=\partial_t f_t|_0\), and let
\(H_\A(V),H_\Q(V)\) denote the mixed second derivatives \(\partial_t\partial_{\bar t}|_0\) of the
energies. Write
\(a=a_f,\ F=|V|_h^2,\ b=h(V,f')\), taking \(h\) linear in the first variable. Local potentials and joint
holomorphicity give
\begin{equation}\label{eq:4}
\partial_t a_{f_t}|_0=\partial_z b,\qquad
 \partial_t\partial_{\bar t}a_{f_t}|_0=D F,\qquad
 H_\A(V)=\int_\D DF\dd .
\end{equation}
For example, \(a_{f_t}=D(p\circ f_t)\) locally, and the mixed derivative in \(t\) of the potential
pullback is \(F\). These identities are intrinsic. Section~\ref{sec:2} gives \(C^2\) dependence of area
densities in \(L^2\), so these derivatives are integrable. The Green operator on \(L^2\) is bounded, by
the Dirichlet estimate or the square-integrability of its logarithmic kernel. Thus
\[
 \frac12 H_\Q(V)=\int_\D (DF)(Ga)\dd
    +\int_\D\overline{\partial_z b}\,G(\partial_z b)\dd .
\]
In the first term use self-adjointness and \(G(DF)=P[F]-F\), where \(P[F]\) is the harmonic extension of
the boundary values. The equality holds weakly since \(F\in W^{1,2}\), \(DF\in L^2\), by uniqueness of
the Dirichlet solution. For the second term let \(u=G(\partial_z b)\), so \(u\in W^{1,2}_0\). Then
\[
 \int_\D\overline{\partial_z b}\,u\dd
 =\int_\D|\partial_z u|^2\dd
 =-\int_\D\bar b\,\partial_{\bar z}u\dd
 \ \le\ \|b\|_2\,\|\partial_z u\|_2 .
\]
Here the integral on the left is real, and \(\|\partial_z u\|_2=\|\partial_{\bar z}u\|_2\) by
approximation by compactly supported smooth functions. Hence this term is at most \(\int |b|^2\dd\le\int
Fa\dd\). The two interior contributions cancel in the upper bound, giving
\begin{equation}\label{eq:5}
H_\Q(V)\le 2\A(f)\max_{\T}|V|_h^2.
\end{equation}
The estimate only uses the size of $V$ on the circle. The frame need not be bounded uniformly in the
interior as the extremal disc varies. Equations \eqref{eq:4}--\eqref{eq:5} give the normalized area and
Green estimates of Li, Sun, Wang and Zhou \cite[Proposition 4.4 and Lemma 4.7]{LSWZ} for the variations
used here. See also \cite{QT}.

For later use, whenever \(F\) is continuous on the closed disc, smooth inside and \(DF\in L^1\), Green's
formula shows that the circular mean \(m_F(r)\) satisfies
\begin{equation}\label{eq:6}
\int_\D DF\dd=\lim_{r\uparrow1}\frac r2 m_F'(r)
              =\lim_{r\uparrow1}\frac{m_F(1)-m_F(r)}{1-r^2}.
\end{equation}
The first limit exists by integrability, and the second follows by integration.

\section{Projection onto the space of marked jets}\label{sec:4}
Let \(a_i\in\D\) be a nonempty family of distinct points with \(|a_i|\le\rho<1\). Prescribe orders
\(d_i-1\ge0\), set \(k=\sum d_i\) and list the points with these multiplicities as \(p_1,\ldots,p_k\).
Put
\[
 \beta_p(z)=\frac{z-p}{1-\bar p z},\qquad
 I=\prod_{\ell=1}^k\beta_{p_\ell},\qquad
 \HH=H^2(\D)\ominus I H^2(\D).
\]
Then \(\HH\) has orthonormal basis
\[
    e_j(z)=\frac{\sqrt{1-|p_j|^2}}{1-\bar p_jz}
                   \prod_{\ell<j}\beta_{p_\ell}(z),\qquad 1\le j\le k .
\]
Indeed multiplication by a Blaschke factor is isometric with range the functions vanishing at its zero,
and its orthogonal complement is the reproducing kernel line there. Iterate this decomposition. A Hardy
function vanishes to the required orders exactly when it belongs to \(I H^2\), by division by the finite
product. Consequently orthogonal projection onto \(\HH\) preserves the jets, and evaluation on those
jets gives a linear isomorphism by dimension. Here vanishing for order \(d_i-1\) means that the
difference is divisible by \((z-a_i)^{d_i}\).

Write \(\mathcal W=\HH\otimes\C^n\), \(N=nk\) and \(C_\rho=k(1+\rho)/(1-\rho)\). On the unit circle,
\begin{equation}\label{eq:7}
\sum_{j=1}^k|e_j|^2=|I'|\le C_\rho,\qquad
               |w|^2\le C_\rho\|w\|_{H^2}^2\quad(w\in\mathcal W).
\end{equation}
The first identity follows by taking the angular logarithmic derivative of \(I\). These bounds are
uniform even as the points approach each other.

\paragraph{Shifting a variation.} Put \(M=B^*hB\) for the frame in Section~\ref{sec:2}. A unit vector
\(w\in\mathcal W\) gives the field \(Bw\). Its shift \(BIw\) is realized by \eqref{eq:3} and preserves
all marked jets for every parameter value, since the change of graph coordinate vanishes to order
\(d_i\) at \(a_i\). Moreover
\begin{equation}\label{eq:8}
H_\A(BIw)-H_\A(Bw)=
       \av_\T |I'|\,|w|^2\le C_\rho .
\end{equation}
Apply \eqref{eq:4} and \eqref{eq:6} to \((|I|^2-1)|Bw|_h^2\). The second factor is continuous up to the
circle with boundary value \(|w|^2\). The radial derivative of \(|I|^2\) there is \(2|I'|\). All
integrated Laplacians used here exist by \eqref{eq:4}.

\section{The trace estimate and a uniform initial competitor}\label{sec:5}
Suppose \(\Ric(h)\ge-\eps h\), with \(\Ric_{i\bar j}=-\partial_i\partial_{\bar j}\log\det h\). Trace the
Hermitian form \(w\mapsto H_\A(Bw)\) on \(\mathcal W\) using its Hardy norm. Set
\[
 L(z)=\sum_{j=1}^k |e_j(z)|^2,\qquad
 D_0=n\sum_{j=1}^k\int_\D |e_j'|^2\dd .
\]
The displayed \(D_0\) has a finite upper bound \(D_*\) depending only on \(k,n,\rho\), since the
rational formulas have denominators bounded away from zero. We claim
\begin{equation}\label{eq:9}
\operatorname{Tr}_{\mathcal W} H_\A(B\,\cdot)
             \le D_*+C_\rho\eps\A(f).
\end{equation}
In the product orthonormal basis the integrand in \eqref{eq:4} is \(D(L\tr M)\) after summation. Since
\(M=I_n\) on the circle and \(B\) is holomorphic invertible,
\[
 D\log\det M=-\Ric(h)(f',\overline{f'})\le\eps a_f,\qquad
 \tr M-n\ge\log\det M\ge-\eps Ga_f.
\]
The last step uses zero boundary data and the minimum principle. The circular mean at radius \(r\) of
\(G(z,w)\) is \(-2\log\max(r,|w|)\), by the elementary logarithmic mean formula. Thus the mean of
\(Ga_f\) is at most \(-2\log r\,\A(f)\). Apply \eqref{eq:6} to \(L(\tr M-n)\), using \(0\le L\le
C_\rho\) by \eqref{eq:7} and subharmonicity, to obtain \eqref{eq:9}.

\subsection{Varying the metric}
Fix a Kähler metric \(h_0\). When $-K_X$ is nef, Demailly \cite[Proposition 5.1(c)]{Dem} gives metrics
\(h_\eps\) in its class with \(\Ric(h_\eps)\ge-\eps h_\eps\) for all \(\eps>0\). Equivalently, take a
smooth Ricci representative \(\rho_\eps\ge-\eps h_0\) and solve the Aubin--Yau equation
\(\Ric(h_\eps)=\rho_\eps-\eps(h_\eps-h_0)\).

\begin{lem}\label{lem:competitor}
Fix a disc \(f_*\) holomorphic past \(\overline\D\) with marks \(b_i\) and orders \(d_i-1\). There are
discs extending past the circle, with these same jets, of \(h_\eps\)-area at most a common \(C\). 
\end{lem}
\begin{proof}
Use graph coordinates on a slightly larger disc and perturb the fiber coordinate by
\(u\prod_i(z-b_i)^{d_i}\) for \(u\) in a small fixed ball in \(\C^n\). Write
\(h_\eps=h_0+\partial\bdel\varphi_\eps\) in matrix notation. The potentials normalized to mean zero have
bounded \(L^1\) norm by the Green formula on \(X\), since the trace of \(h_\eps\) against \(h_0\) is
positive of fixed integral. Test the areas against a nonnegative smooth cutoff equal to one near
\(\overline\D\) and integrate by parts. On the support of the cutoff derivatives the maps in \(u\) have
uniformly bounded inverse Jacobian, by the graph coordinates and distance from the marks. The average
absolute potential term is bounded by Fubini. The \(h_0\) term is uniformly bounded by smoothness. In
detail, let $\chi$ be the cutoff, let $f_u$ denote the perturbations and let $du$ be probability measure
on the parameter ball. Then
\[
 \int\A_{h_\eps}(f_u)\,du
 \le C_0+\int_{\operatorname{supp} D\chi}
 |D\chi(z)|\left(\int|\varphi_\eps(f_u(z))|\,du\right)d\nu(z)
 \le C_0+C_1\|\varphi_\eps\|_{L^1(X)}.
\]
The constants depend on the graph chart and the cutoff. Taking one parameter with area at most this
average proves the claim.
\end{proof}

\section{The extremal problem with moving marks}\label{sec:6}
The next proposition combines the Green energy estimate of Section~\ref{sec:3} with the trace bound.

\begin{prop}\label{prop:dilate}
Suppose $-K_X$ is nef. Let $f_*$ be holomorphic on a neighborhood of $\overline\D$. Fix a nonempty finite family of distinct marks $b_i\in\D$
with positive multiplicities $d_i$. For every $R>1$ there exists a holomorphic map $F_R\colon R\D\to
X$ with
\[
 j_{b_i}^{d_i-1}F_R=j_{b_i}^{d_i-1} f_* \quad\text{for every }i.
\]
\end{prop}

We prove the proposition in this section and the next.
Fix \(f_*,b_i,d_i\) as above. Choose \(\max_i |b_i|<s<1\), put \(\rho=\max_i |b_i|/s\), and choose an integer
\[
                   m>D_*+(N-1)C_\rho+1.
\]
Given \(R>1\), take \(s\le|\la|\le R\) and holomorphic discs \(f:\D\to X\) subject to the jet conditions
\begin{equation}\label{eq:10}
j_{b_i/\la}^{d_i-1}f =j_{b_i/\la}^{d_i-1}\big(z\mapsto f_*(\la z)\big)
                  \quad\text{for each }i.
\end{equation}
Only germs are used on the right. Maximize, for a metric \(h_\eps\),
\begin{equation}\label{eq:11}
|\la|^{2m}-c\A(f)-\delta\Q(f) .
\end{equation}
Take \(c>0\) independent of \(\eps,R\) with \(cC<(1-s^{2m})/3\). Choose \(\eps>0\) small as specified
below. For this fixed metric take \(\delta>0\) sufficiently small that the test from
Lemma~\ref{lem:competitor} with \(\la=1\) gives a value strictly greater than \(s^{2m}\). It has finite
Green energy since it extends past the closed disc.

There is a maximizer \((g,\la_0)\) by Lemma~\ref{lem:compact}. Both energies are bounded along the tail of a
maximizing sequence. The moving nodes stay inside a compact subdisc, so smooth local convergence preserves
\eqref{eq:10}. Put \(P=|\la_0|^{2m}\), \(A=\A(g)\). We have \(|\la_0|>s\) and \(A\le R^{2m}/c\).

Suppose \(|\la_0|<R\). For \(r<1\) close to one, \((g_r,r\la_0)\) is admissible. Green energy decreases
under contraction. Thus
\begin{equation}\label{eq:12}
c\int_{r<|z|<1}a_g\dd\le (1-r^{2m})P.
\end{equation}
In particular \eqref{eq:2} applies. Take the frame \(B\) of Section~\ref{sec:2} and the space \(\mathcal
W\) of Section~\ref{sec:4} at \(a_i=b_i/\la_0\). The radial field in these coordinates is
\[
                v(z)=B(z)^{-1}z g'(z).
\]
It belongs to the vector Hardy space and \(\|v\|_{H^2}^2\le mP/c\). Indeed the squared norm of \(v\) on
the annulus is bounded by \((1+o(1))a_g\) by continuity and boundary unitarity of $B$. Divide
\eqref{eq:12} by \(1-r^2\) and use the monotonicity of the circular means of \(|v|^2\), whose limit
equals the squared Hardy norm.

Let \(w\) be the orthogonal projection of \(v\) onto \(\mathcal W\). It retains exactly the required
jets of \(v\) and satisfies \(\|w\|^2\le mP/c\), with no separation constant for the nodes.

\section{The radial direction and its complement}\label{sec:7}
\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:dilate}]
Take \eqref{eq:3} with parameter space \(\mathcal W\). We can vary \(\la\) as \(\la_0(1+t)\) for complex
\(t\) near zero, correcting the disc holomorphically in these parameters to keep \eqref{eq:10}. In fact
take the differences of Taylor coefficients in fixed target charts at the moving points \(a_i/(1+t)\).
Their differential in the disc parameters is evaluation of jets of \(B\mathcal W\) at \(a_i\), an
isomorphism by Section~\ref{sec:4} and holomorphic invertibility of the frame. Apply the holomorphic
implicit function theorem.

The derivative of this correcting parameter at zero is \(w\). To check the moving-node terms, the local
family of germs \(z\mapsto g((1+t)z)\) satisfies \eqref{eq:10} near every moving node by substitution,
whether or not it exists on the whole disc. It has derivative \(zg'\), and \(Bw\) has exactly the same
jets at every node. Uniqueness for the linearized equations proves the assertion. In a chart, if $T(z)$
denotes the difference of the initial germs at a node $a_i$, the derivative of $T^{(j)}(a_i/(1+t))$ at
zero contains the term $-a_iT^{(j+1)}(a_i)$. For $j=d_i-1$ that term need not vanish. Comparing the two
families at the same moving node cancels it.

Let \(H(y)=H_\A(By)\), \(J(y)=H_\Q(By)\) on \(\mathcal W\). The mixed second derivative of \eqref{eq:11}
on the corrected parameter curve gives
\begin{equation}\label{eq:13}
m^2P\le cH(w)+\delta J(w).
\end{equation}
Indeed, $\partial_t\partial_{\bar t}|1+t|^{2m}|_{t=0}=m^2$, and the chain rule for the Levi form of a
holomorphic parameter curve involves only its first derivative. In particular \(w\ne0\). For the unit
vector \(e=w/\|w\|\), \eqref{eq:13} and the norm bound give \(mc\le cH(e)+\delta J(e)\).

For any unit \(y\in\mathcal W\), vary the disc with field \(BIy\) at fixed \(\la_0\). All constraints
remain satisfied by \eqref{eq:8} and its construction. Maximality gives \(0\le cH_\A(BIy)+\delta
H_\Q(BIy)\). Thus by \eqref{eq:5}, \eqref{eq:7} and \eqref{eq:8},
\[
         cH(y)\ge -cC_\rho-2\delta C_\rho A,\qquad
         J(e)\le 2 C_\rho A .
\]
Apply the first inequality to an orthonormal basis of \(e^\perp\) and then use \eqref{eq:9}. This yields
\[
 m\le D_*+(N-1)C_\rho+C_\rho A\left(\eps+\frac{2N\delta}{c}\right).
\]
The choices of constants are made before taking the maximum. First fix $R,m,c$. Take $\eps$ such that
$C_\rho\eps R^{2m}/c<1/2$. After fixing the metric take $\delta$ small enough for the test in
Lemma~\ref{lem:competitor} and for $2NC_\rho\delta R^{2m}/c^2<1/2$. Since $A\le R^{2m}/c$, the last term
is less than one. This contradicts our choice of $m$.

It follows that the maximum occurs at \(|\la_0|=R\). Consequently there is a holomorphic map on
\(|z|<R\) agreeing with the original jets at all \(b_i\), obtained by \(z\mapsto g(z/\la_0)\). For a
fixed metric with nonnegative Ricci curvature the same proof takes \(\eps=0\) and gives area at most
\(R^{2m}/c\) on this disc. The constant $c$ is independent of $R$.
\end{proof}

\section{Initial germs, lifts and avoidance}\label{sec:8}
We now prove the interpolation assertion of Theorem~\ref{th:jets} when $E$ is empty. We first work on
$X$ itself. Let \(u_i\in\C\) be distinct and \(F_i\) holomorphic germs there. We first construct an
initial disc with the desired data in possibly different source coordinates.

Choose distinct real points \(t_i\) in the interior of a compact interval. A smooth path in \(X\) can
agree near each \(t_i\) with \(F_i(u_i+t-t_i)\), using connectedness to join the arcs. There is a real
analytic path with these finite real jets. Indeed embed the underlying real analytic manifold real
analytically in Euclidean space by the real analytic embedding theorem of Grauert \cite{Gra}.
Approximate the path in \(C^{\max d_i}\) by vector polynomials, by approximating the highest derivative
and integrating. Correct the small errors at the marked points by fixed Hermite interpolation
polynomials. Compose with the real analytic nearest-point projection in a tubular neighborhood of the
compact arc in the embedded manifold. This preserves the jets.

The analytic arc extends to a holomorphic map \(h\) on a thin simply connected bounded complex
neighborhood of the interval, by local complexification and uniqueness on overlaps. Its complex jets are
the specified jets in the translated coordinates. Using a Riemann map and a radial shrink close to one,
obtain a univalent \(\eta\) on a neighborhood of \(\overline\D\) into that neighborhood with
\(t_i=\eta(b_i)\), \(b_i\in\D\). Apply Proposition~\ref{prop:dilate} to \(f_*=h\circ\eta\).

Choose a polynomial \(P_0\) whose Taylor expansions at \(u_i\) agree to order \(d_i-1\) with
\(\eta^{-1}(t_i+z-u_i)\). This is ordinary Hermite interpolation. Choose \(R\) larger than one and the
maximum of \(|P_0|\) on the prescribed closed disc. Composing the radius-\(R\) map with \(P_0\) realizes
exactly the required jets on a neighborhood of that disc.

\paragraph{Covers.} For a connected unramified covering, start with the smooth and analytic arcs on the
covering itself. Project the initial map and fix its chosen lift. Include a mark at zero if necessary.
After projecting the jets, impose \eqref{eq:10} downstairs and require the lift fixed by the value at
zero to hit the prescribed sheets at all marks. This condition survives local uniform convergence, by
lifting along compact paths to the marks and using evenly covered neighborhoods at their ends. It is
preserved under small variations satisfying \eqref{eq:10} and under radial contraction. The test discs
in Section~\ref{sec:5} satisfy it by continuous variation from the initial disc with marked values
fixed. Thus the argument produces the required lifted discs, with compactness used only downstairs.

\paragraph{Omitting an analytic set.} On a slightly larger disc perturb the resulting graph coordinates
by \(u\prod_i(z-u_i)^{d_i}\). At unmarked points evaluation is submersive in the parameter \(u\in\C^n\).
The inverse image of an analytic set of codimension at least two therefore has complex dimension at most
\(n-1\). Its projection to parameter space has measure zero, by smooth stratification and Sard's
theorem. The marked values already avoid the set. A small parameter outside this projection proves the
assertion. This proves finite interpolation in the compact case.

\section{A polynomial area bound}\label{sec:9}
The trace in \eqref{eq:9} sums over $nk$ modes. For a metric of nonnegative Ricci curvature we can
instead trace over the $n$ target coordinates for one scalar function at a time. This makes the exponent
linear in the total jet length $k$ at fixed $n$ and $\rho$.

\begin{theorem}\label{th:area}
Under the hypotheses of Proposition~\ref{prop:dilate}, suppose $h$ is a fixed Kähler metric with
$\Ric(h)\ge0$. Fix $\max_i |b_i|<s<1$, set $\rho=\max_i |b_i|/s$, let $k=\sum_i d_i$ and set
$C_\rho=k(1+\rho)/(1-\rho)$. Put
\[
                           m=\lceil 2 n^2 C_\rho\rceil+1 .
\]
There exists $C>0$ independent of $R>1$ such that the interpolant $F_R$ of Proposition~\ref{prop:dilate}
can be chosen with
\[
         \int_{|z|<R}|F_R'(z)|_h^2\,d\nu(z)\le C R^{2m}.
\]
\end{theorem}
\begin{proof}
In the extremal problem of Section~\ref{sec:6} take $\eps=0$, use the indicated value of $m$ and fix
$c>0$ as before. We show that an interior maximizer is impossible.

For any scalar \(a\in\HH\) put \(\mathcal D(a)=\sum_{j\ge0}j|\widehat a_j|^2\), where \(\widehat a_j\)
are Taylor coefficients. Then
\[
              \mathcal D(a)\le (C_\rho-1)\|a\|_{H^2}^2.
\]
Indeed \(\tilde a=I\bar z\bar a\) on the circle has no negative Fourier modes by \(a\perp I H^2\), and
is smooth there. With normalized arclength and \(z=e^{i\theta}\), integrating \(\overline{\tilde
a}(-i\partial_\theta)\tilde a\) gives
\[
       \mathcal D(\tilde a)=\av_\T (|I'|-1)|a|^2-\mathcal D(a)\ge0.
\]
Here \(I,e_j\) refer to Section~\ref{sec:4} and need only be chosen after finding the extremum.

Use the notation of Section~\ref{sec:7}. For each such \(a\) and the constant orthonormal coordinate
vectors \(u_i\) of \(\C^n\), the proof of \eqref{eq:9} gives the more local estimate
\[
                  \sum_{i=1}^n H(a u_i)\le n\mathcal D(a).
\]
It is just the integral of \(D(|a|^2\tr M)\) bounded by that of \(D(n|a|^2)\). Set \(S=C_\rho(1+2\delta
A/c)\). By \eqref{eq:8} and the shifted variations, \(P_1=H+S\|\cdot\|^2\) is positive semidefinite.
Thus for \(e=\sum a_i u_i\) of norm one the triangle inequality for its seminorm gives
\[
 P_1(e)\le n\sum_i P_1(a_i u_i)
 \le n\sum_i\sum_j P_1(a_i u_j)
 \le n^2(C_\rho-1+S).
\]
But \eqref{eq:13} and \eqref{eq:5} imply \(m\le H(e)+2\delta A C_\rho/c\), which is at most \(P_1(e)\).
Since \(A\le R^{2m}/c\), choosing \(\delta\) sufficiently small gives a contradiction. Changing
variables in the area integral for $F_R(z)=g(z/\la_0)$ gives the bound with $C=1/c$.
\end{proof}

\section{Removing a normal crossings divisor}\label{sec:10}
We return to Theorem~\ref{th:jets} when $E\ne\varnothing$. We work on $X=\bar X\setminus E$ and fix a
Kähler metric $h_0$ on $\bar X$.

\begin{prop}\label{prop:complete}
The interpolation assertion of Theorem~\ref{th:jets} holds if $X$ admits Kähler metrics $h_\eps$ with
the following properties for arbitrarily small $\eps>0$.
\begin{enumerate}
\item For each fixed \(\eps\) the metric is complete and \(h_\eps\ge c_\eps h_0\) for some \(c_\eps>0\).
\item \(\Ric(h_\eps)\ge-\eps h_\eps\) on \(X\).
\item \(h_\eps=h_0+\partial\bdel\varphi_\eps\) on \(X\), where after adding constants the potentials
have uniformly bounded \(L^1(\bar X,h_0^n)\) norms.
\end{enumerate}
\end{prop}
\begin{proof}

In the maximization take at least one marked value, adding the origin as a mark if necessary. Apply
Lemma~\ref{lem:compact} in \(\bar X\) to the metric \(h_0\), using property 1 for both energies. The
limiting holomorphic map takes the required interior value. It omits \(E\) on the entire disc by Hurwitz
applied to local defining functions, since otherwise it would map into \(E\) identically. Thus
convergence is locally uniform in \(X\), with convergence of jets, and Fatou applies to the \(h_\eps\)
energies. Prescribed lifts persist as before.

In the interior case the maximizing disc \(g\) satisfies \eqref{eq:12}, so extends continuously in
\(\bar X\) by \eqref{eq:1}--\eqref{eq:2} for \(h_0\). We must ensure that its boundary stays in \(X\).
Choose \(r_j\uparrow1\) with uniformly bounded mean squared \(h_\eps\)-speed on those circles using
\eqref{eq:12}. Their \(h_\eps\)-lengths are bounded. By finite area, almost every radial segment from
$|z|=1/2$ to the circle has finite image length in \(h_\eps\), by Fubini and Cauchy--Schwarz. Fix one.
The images of the circles now lie in a common bounded ball of this complete metric, hence in a compact
subset of \(X\) by Hopf--Rinow. Their uniform convergence in \(\bar X\) puts the entire boundary in that
same compact set. The closed graph therefore has the neighborhoods needed for Section~\ref{sec:2}.

The initial competitor in Section~\ref{sec:5} ranges in a fixed relatively compact part of \(X\), since
one can shrink the perturbation ball before varying \(\eps\). Property 3 suffices for its area bound.
All variations of the extremal disc take place near its compact image in \(X\), so
Sections~\ref{sec:2}--\ref{sec:8} apply with these metrics.
\end{proof}

\section{Construction of complete metrics}\label{sec:11}
We verify the hypotheses of Proposition~\ref{prop:complete}. Write $E=\sum_i E_i$.
Use Hermitian matrices for forms, suppressing the fixed factor \(i\), so the Ricci convention is
\(-\partial\bdel\log\det\). Choose smooth Hermitian norms on the divisor lines and defining sections
\(s_i\). On \(X\) put
\[
 b_i=-\log\|s_i\|^2,\qquad H=2\sum_i\log b_i,\qquad
                 \omega=\eps h_0-\partial\bdel H .
\]
For fixed \(\eps\), rescale the norms so the \(b_i\) are sufficiently large. In fact \(\partial\bdel
b_i\) extends smoothly, so that
\[
 \omega=\eps h_0-2\sum_i b_i^{-1}\partial\bdel b_i+
              2\sum_i b_i^{-2}\partial b_i\otimes\bdel b_i
\]
dominates \((\eps/2)h_0\) plus the last sum. In normal crossings coordinates \(z_1,\ldots,z_n\) with
\(E\) given by \(z_1\cdots z_j=0\), this is a complete cusp metric, comparable to a smooth positive
metric plus the terms
\(\left|dz_i\right|^2/(|z_i|^2\log^2 |z_i|^2)\) near the corresponding components. In particular \(H\)
is a proper exhaustion with bounded complex Hessian relative to \(\omega\).

Nefness and the \(\partial\bdel\)-lemma give a smooth positive volume form \(\mu\) on \(\bar X\) for which
\[
       \sigma=-\partial\bdel\log\left(\mu/\prod_i\|s_i\|^2\right)
                            \ \ge-\eps h_0\qquad\text{on }X .
\]
Indeed the left side, computed from the volume density, extends as a smooth representative of the log
anticanonical class, and multiplying \(\mu\) by a positive smooth function adjusts it by any potential.
Factors of \(2\pi\) can be absorbed in the choice of representative. Set
\[
             F=\log\frac{\mu}{\omega^n\prod_i(\|s_i\|^2 b_i^2)}.
\]
Solve on \(X\), for this fixed \(\eps\),
\begin{equation}\label{eq:14}
\begin{gathered}(\omega+\partial\bdel u)^n=e^{u+F}\omega^n,\qquad u\ \text{bounded},\\
 C^{-1}\omega\le\omega+\partial\bdel u\le C\omega .\end{gathered}
\end{equation}
Sections~\ref{sec:12}--\ref{sec:13} give the analytic details. No bound on \(C\) uniform in \(\eps\) is required.

Set \(\varphi_\eps=(u-H)/\eps\) and \(h_\eps=(\omega+\partial\bdel u)/\eps\). Then
\[
 \begin{aligned} h_\eps&=h_0+\partial\bdel\varphi_\eps,\\
 \Ric(h_\eps)&=\sigma-\partial\bdel(u-H)
              \\
   &=\sigma+\eps h_0-\eps h_\eps\ge-\eps h_\eps .\end{aligned}
\]
The potential is locally bounded above at the boundary, so extends as an \(h_0\)-plurisubharmonic
function by removable singularities. With mean zero its \(L^1\) norm is bounded as in
Section~\ref{sec:5}, now using the positive current of fixed mass. This proves all three properties once
we solve \eqref{eq:14}.

\section{The cusp equation at a fixed scale}\label{sec:12}
We solve the equation of Section~\ref{sec:11} by the continuity method of Kobayashi, Tian and Yau. Compare Guenancia \cite[Section
1.3, Lemma 1.6 and Theorem 1.7]{Gue}. We explain the estimates for the precise choice \(H=2\sum\log
b_i\) to make the normalization in \eqref{eq:14} explicit.

\paragraph{Local geometry.} Work in quasi-coordinates, holomorphic local diffeomorphisms from polydiscs
which need not be injective. In each coordinate near a deleted component use
\[
 z_i=e^{i\theta_i}\exp\left(-R_i\frac{1+\zeta_i}{1-\zeta_i}\right),
                       \qquad R_i=-\log|z_i(0)|.
\]
Use ordinary smaller coordinate discs in the remaining directions. Finitely many normal crossings charts
and their relatively compact subcharts suffice. For each sufficiently small \(|z_i(0)|\) the displayed
map on \(|\zeta_i|\le1/2\) stays inside the corresponding punctured coordinate disc. Coordinates bounded
away from zero can instead be treated by ordinary charts.

The pulled-back metric is uniformly equivalent to the Euclidean metric on smaller polydiscs, with
derivatives of every fixed order bounded independently of the centers. Indeed \(b_i/R_i\) is twice the
real part of the indicated fraction plus a smooth bounded term divided by \(R_i\). All derivatives are
bounded and \(b_i/R_i\) stays strictly positive. The cusp summands control the normal directions, while
the smooth background controls the other directions. Pullbacks of smooth compact data have bounded
derivatives since derivatives of \(z_i\) decay exponentially up to polynomial factors in \(R_i\). In
\(F\), the Jacobian squared cancels the factors \(|z_i|^2\) and contributes one \(R_i^2\) per such
direction, canceled by \(b_i^2\). Thus \(F\) has the same uniform derivative bounds. The metric has
bounded curvature. Local potentials of \(\omega\) can be taken with uniform bounds by subtracting the
constant log terms.

\paragraph{Continuity.} Replace \(F\) by \(tF\) for \(0\le t\le1\) in \eqref{eq:14}, starting at
\(u=0\). Use the spaces of functions with uniformly bounded \(C^{j,\alpha}\) norms in these coordinates
on smaller balls, \(0<\alpha<1\), with \(j\ge2\) on the right and \(j+2\) on the left. Equivalently one
can take balls of fixed smaller radius in all the above parametrizations, recentering when needed. The
changes of local inverse branch have uniformly bounded derivatives on still smaller balls by the metric
bounds and holomorphicity. The same norms can be defined using bounded covariant derivatives and local
Hölder seminorms in these balls.

For a solution with \(\omega_u=\omega+\partial\bdel u\) uniformly equivalent to \(\omega\), the
linearization \(\Delta_u-1\), \(\Delta_u=\tr_{\omega_u}\partial\bdel\), is invertible. For a bounded
right side solve on a smooth relatively compact exhaustion with zero Dirichlet data. The maximum
principle bounds the sup norm by that of the right side. Interior Schauder estimates and local
compactness give a global solution of the linearized equation. Applying the estimates again in the
uniform quasi-coordinates gives the bounded inverse estimate. To see uniqueness for bounded solutions
test maxima after subtracting \(\eta H\), and minima after adding \(\eta H\), then let
\(\eta\downarrow0\). Indeed \(\Delta_u H\) is bounded for each solution by equivalence of the metrics.
This proves openness by the implicit function theorem.

\section{Uniform estimates along the continuity path}\label{sec:13}
\paragraph{Zeroth order.} In the same way apply the determinant equation at maxima of \(u-\eta H\) and
minima of \(u+\eta H\). At the former, \(\partial\bdel u\le C\eta\omega\), with the reversed lower
estimate at the latter. The values of \(u\) there approach its supremum and infimum, as is seen by
comparison with each fixed point of \(X\). Hence

\[
                             |u|\le\|F\|_\infty .
\]

\paragraph{Metric comparison.} Put \(S=\tr_{\omega_u}\omega\). Since
\[
 \Ric(\omega_u)=\Ric(\omega)-t\partial\bdel F+\omega-\omega_u
                    \ge -\omega_u-C_1\omega ,
\]
the Chern--Lu inequality for the holomorphic identity map gives
\[
                      \Delta_u\log S\ge -1-C_2 S.
\]
In detail the gradient term in the Bochner formula for the squared norm of the differential dominates
the term subtracted when taking its logarithm, by Cauchy--Schwarz. In a source orthonormal frame
diagonalizing the target with eigenvalues \(\lambda_i\), the Ricci term is at least
\(-S-C_1\sum\lambda_i^2\). The target curvature term is bounded below by \(-C S^2\) by the upper
bisectional bound. Divide by \(S\). All constants here are independent of \(t\). As \(\Delta_u u=n-S\),
\[
          \Delta_u(\log S-(C_2+1)u)\ \ge\ S-1-n(C_2+1).
\]
The tested function is bounded for each solution. At a maximum after subtracting \(\eta H\), the upper
bound on its Laplacian is \(C\eta S\). Passing to the supremum and using the zeroth order bound controls
\(S\) uniformly. This gives the lower metric bound. The volume equation then gives the upper one.

\paragraph{Closedness.} In quasi-coordinates the Euclidean Laplacian of \(u\) is bounded. Local Poisson
estimates therefore give uniform interior \(C^{1,\alpha}\) bounds for any \(\alpha<1\). Apply Wang
\cite[Theorem 1.1]{Wan} to a local potential of \(\omega_u\). It is bounded, the determinant and its
reciprocal are bounded with a Hölder estimate, and the Laplacian is bounded. The estimate gives
$C^{2,\beta}$ control for $0<\beta<\alpha$. Uniform ellipticity and differentiated Schauder estimates
then give bounds of every fixed higher order. Local convergence along a subsequence passes these
estimates to a solution at any limiting parameter. Thus \eqref{eq:14} is solvable.
Proposition~\ref{prop:complete} now proves the interpolation assertion of Theorem~\ref{th:jets} in full.
\section{Vanishing of the intrinsic pseudometrics}\label{sec:14}
\begin{proof}[Proof of the vanishing assertions in Theorems~\ref{th:vanish} and~\ref{th:jets}]
Write $M=Y\setminus Z$. With the Poincaré metric normalized to have density one at the origin, the
distance form of the Lempert function is
\[
 \ell_M(x,y)=\inf\{\operatorname{arctanh}|r|\mid f\colon\D\to M
 \text{ holomorphic},\ f(0)=x,\ f(r)=y\}.
\]
Given $x,y$ and $0<r<1$, use the two order-zero jets $f(0)=x$ and $f(r)=y$. Theorem~\ref{th:jets} yields
a single disc with those values. Consequently
\[
         0\le d_M(x,y)\le\ell_M(x,y)\le \operatorname{arctanh}r.
\]
Sending $r$ to zero gives both distance statements.

For $v\in T^{1,0}_xM$ and any $L>0$, choose a germ with value $x$ and first derivative $Lv$ in a
coordinate neighborhood. The same theorem with $d_1=2$ realizes this derivative on the unit disc. Hence
the Kobayashi--Royden pseudometric satisfies $\kappa_M(x;v)\le 1/L$, which gives pointwise vanishing in
every direction.

If \(c_1(X)=0\) in real cohomology, the anticanonical bundle is nef. Alternatively apply the proof with
a single Ricci-flat Kähler metric supplied by Yau's theorem \cite{Yau}. In this case no approximation of
the metric is needed.
\end{proof}

\section{Interpolation on effective Kähler orbifolds}\label{sec:orb}

Let \(\bar X\) be a connected compact effective Kähler orbifold of dimension \(n\ge1\). Let \(E\) be a
reduced divisor with simple normal crossings in orbifold charts, possibly empty. Its components are
orbifold Cartier divisors, each with smooth reduced inverse image in local uniformizations. Write
\(X=\bar X\setminus E\). Suppose that
\[
                          -(K_{\bar X}^{\mathrm{orb}}+E)
                             \quad\text{is nef}.                    \tag{N}\label{eq:nef}
\]
Nefness means the Ricci class minus the class of the boundary has smooth orbifold representatives in its
Bott--Chern class bounded below by \(-\epsilon h_0\) for every \(\epsilon>0\), for a fixed orbifold
Kähler metric \(h_0\). We absorb the conventional factor \(2\pi\) in the choice of representative.

In a uniformizing chart $U/G$, a jet at a marked point means a jet of a holomorphic lift to $U$, up to
the action of $G$. A disc is locally liftable if near every source point it is the projection of a
holomorphic map into a uniformizing chart. We use these discs in the definitions of the Lempert function
and the Kobayashi pseudodistance. For the infinitesimal pseudometric at a given lifted point we measure
derivatives of the local lifts.

\begin{theorem}[Orbifold interpolation]\label{th:orb}
Under \eqref{eq:nef}, let $u_i$ be finitely many distinct points of a bounded disc $\Omega$ and
prescribe a holomorphic curve jet of any finite order at each $u_i$ in a chart of $X$. There is a
locally liftable holomorphic disc on a neighborhood of $\overline\Omega$ realizing all the jets and
meeting the locus of trivial stabilizers. Given a closed analytic subset of codimension at least two,
the map can avoid it away from the marked parameters.

The one-disc Lempert function and Kobayashi pseudodistance vanish identically. The infinitesimal
pseudometric vanishes in every chart direction, including directions at points with stabilizers.
\end{theorem}

\subsection{Chart changes and frames}
Use local charts \(U/G\), with \(U\) a ball in \(\C^n\) and \(G\) finite acting faithfully and linearly,
after shrinking and centering. The free locus is the open set of trivial stabilizers. Its complement is
locally the image of a finite union of proper fixed spaces. The free locus is dense and connected since
the orbifold is connected and the omitted sets have complex codimension at least one.

We work with holomorphic maps of a disc to the underlying space that admit local holomorphic lifts and
hit the free locus. We prescribe an additional free value when needed. The inverse image of the nonfree
locus is then discrete. Two lifts into the same chart on a connected open set differ by one constant
group element. They do so near a free value and the identity principle extends the comparison. Its
uniqueness follows at a free point. Consequently changes of charts along the disc satisfy the cocycle
law, including at points with stabilizers. A lift is available on any simply connected part of the
source mapping into one chart. Indeed the germs of lifts there form a finite covering, locally trivial
by this description. Data in a chart are understood up to the action of its finite group.

Let \(P\to X\) be the holomorphic frame space of the orbifold tangent bundle. In each chart take \({\rm
Fr}(TU)/G\). The action on frames is free, since a finite-order transformation fixing a point with
identity differential acts trivially in linearizing coordinates. The frame quotients glue to a smooth
complex manifold \(P\), with connected fibers and connected total space. It has a canonical holomorphic
map of vector bundles
\[
              TP\xrightarrow{\ \theta\ }P\times\C^n ,
              \qquad \theta_e(\xi)=e^{-1}d\pi_U(\xi)
\]
on any local representative \(e\) over \(U\), where \(\pi_U\) projects frames to \(U\). It is invariant
under chart changes and surjective. This is the solder form. Its kernel consists of vertical frame
directions. A map into \(P\) projects to a disc with local holomorphic lifts, and its first variations
in charts are read through \(\theta\), even at a branch value.

We use the metric bounds of Proposition~\ref{prop:complete} in orbifold charts. The next argument
establishes all three bounds, including the case of empty boundary.

\subsection{Complete orbifold metrics}
Use the construction of Section~\ref{sec:11}, taking smooth orbifold line metrics and orbifold defining
sections for the components of $E$. Condition~\eqref{eq:nef} gives the required representative $\sigma$
by adjusting an orbifold volume form by a smooth potential. In a uniformizing ball the estimates for the
metric $\omega$ and for the density $F$ are precisely the computations of Sections~\ref{sec:11}
and~\ref{sec:12}. When $E$ is empty, take $H=0$ and $\omega=\eps h_0$.

For clarity we give the changes needed in solving \eqref{eq:14} on the orbifold. For the compact case
compare Faulk \cite{Faulk}. Take invariant functions whose lifts have the uniform Hölder bounds of
Section~\ref{sec:12}. Finite chart groups preserve the pulled-back equation. For a solution with
\(\omega_u=\omega+\partial\bdel u\) uniformly equivalent to \(\omega\), the linearization
\(\Delta_u-1\), \(\Delta_u=\tr_{\omega_u}\partial\bdel\), is invertible. Solve weakly on regular
sublevels of \(H\) with zero Dirichlet data, or on the compact orbifold if \(E\) is empty. Regular
levels exist by Sard in charts. The negative operator has coercive energy \(\int (|\partial
v|^2_{\omega_u}+|v|^2)\omega_u^n\), so Lax--Milgram applies. Testing by positive and negative
truncations bounds the sup norm by the sup norm of the right side. A local test function upstairs may be
averaged over the finite group without changing either pairing. Thus the weak equation holds for all
local tests upstairs, giving ordinary interior elliptic regularity.

The diagonal exhaustion argument of Section~\ref{sec:12} now gives the bounded inverse in these spaces.
For a compact orbifold the exhaustion is unnecessary. The maximum principle for the exhaustion function,
the trace inequality and the regularity estimates in Section~\ref{sec:13} hold on the lifts, since each
extremum lifts to a local extremum and the equation there is the ordinary elliptic equation. The limits
are invariant. This proves \eqref{eq:14}, and the same calculation with $\varphi_\eps=(u-H)/\eps$ gives
completeness, the lower metric bound and the Ricci inequality.

The potential is locally bounded above at the boundary, so extends as an \(h_0\)-plurisubharmonic
function by removable singularities. Normalize to supremum zero. The \(L^1\) norms are uniformly
bounded. Indeed in each uniformizing ball adding a fixed local potential for \(h_0\) gives a locally
uniformly upper bounded family of plurisubharmonic functions. Along a subsequence a maximum stays in a
compact subball of one chart. The local compactness theorem gives an \(L^1_{\rm loc}\) convergent
subsequence there since uniform divergence to minus infinity is impossible. On overlapping balls this
excludes divergence again by comparison on a smaller free open set. Continue through a connected finite
atlas with relatively compact subcharts covering \(\bar X\). This rules out any sequence with unbounded
norm.

\subsection{Convergence of lifted discs}
Compute the two energies of Section~\ref{sec:1} on chart lifts. They are well defined by invariance of
$h=h_\eps$. In maximizing \eqref{eq:11} we include a marked value in the free locus at zero. For fixed
$\eps$, bounded $\Q$ forces uniformly small area on small interior balls, as in Lemma~\ref{lem:compact}.
The small-area derivative bound \eqref{eq:1} for $h_0$ holds on lifts. In its rescaling proof the
uniform derivative bound puts a smaller disc in a relatively compact part of a single chart quotient
after passage to a subsequence. The disc lifts there by simple connectivity. The mean value inequality
in the chart rules out a derivative of norm one at vanishing area, and gives the quantitative estimate
after rescaling back.

The metric \(h\) bounds \(h_0\) from below up to a fixed positive constant. Apply \eqref{eq:1} to get
local equicontinuity, pass to a limit in \(\bar X\), and use a diagonal subsequence of local lifts on
simply connected subdiscs, shrinking charts as above. The free value at zero forces the limit to meet
the free locus. It avoids \(E\) by Hurwitz applied to local defining functions in charts, since
otherwise the image would be contained in \(E\). Local limits therefore define a disc of the required
kind. Both energies are lower semicontinuous by Fatou's lemma.
For each marked jet we can choose the local lift that realizes it. The finite groups allow us to fix the
choices on a subsequence. The jet constraints pass to the limit, including when the source points vary
and the limit values have stabilizers.

Under the annular estimate \eqref{eq:2}, the continuous extension obtained in
Proposition~\ref{prop:complete} still has image in $X$. Indeed the image circles of bounded length meet
a common bounded ball along one radial segment of finite length. Closed bounded balls in the complete
locally compact orbifold length metric are compact. On simply connected boundary caps the lifts inherit
the speed estimate of Lemma~\ref{lem:bound} and extend continuously. The restriction to a smaller arc is
$W^{1,2}$ by the same circle estimates in chart coordinates.

Multiply the boundary values on the unit circle by a smooth cutoff supported in the arc and equal to one
on a smaller arc. Take their Cauchy integral over the circle. This holomorphic function has boundary
values in \(W^{1,2}\) by Fourier projection. On the smaller cap it differs from the original chart
coordinate by a function holomorphic across the smaller arc. Indeed apply Cauchy's formula on a circular
segment within the chart, using continuity to pass to its boundary. After subtracting, the remaining
kernels have support away from the smaller arc. The derivative of the Cauchy integral is in Hardy
\(H^2\), hence in area \(L^4\), since Cauchy--Schwarz on coefficients of a square gives
\[
 \int_\D\left|\sum_{j\ge0} a_jz^j\right|^4\dd
                 \le \left(\sum_{j\ge0}|a_j|^2\right)^2 .
\]

Chart changes along the disc thus give a complex vector bundle of lifted tangent spaces on the closed
disc, with continuous \(W^{1,4}\) transitions holomorphic inside. Its boundary transitions have
\(W^{1,2}\) regularity. Near any point of overlap use a common smaller chart. Comparison on the
connected interior of a small cap is by a unique chart identification along the lifts, which extends to
the closed cap. The cocycle identity extends by continuity.

\subsection{A frame up to the circle}
Take a continuous frame of the lifted tangent bundle on the closed disc by contractibility. Approximate
it uniformly by a frame obtained from local holomorphic bases with smooth scalar coefficients, using a
partition of unity and approximation of the local coefficient functions. Its matrices in local charts
are \(W^{1,4}\), with \(W^{1,2}\) boundary values. In this frame the holomorphic structure has the form
\(\bar\partial+A\,d\bar z\). In fact \(A\in W^{1,4}\) up to the boundary. The antiholomorphic
derivatives in the frame matrix hit only the smooth scalar coefficients since the transition matrices
are holomorphic in the interior. Inversion of the uniformly nonsingular frame preserves \(W^{1,4}\).

Extend \(A\) to a slightly larger disc as a \(W^{1,4}\) matrix by Sobolev extension. The extended
operator defines a holomorphic bundle there. Here are details at this regularity. On a small ball of
radius \(r\) use the Cauchy--Green right inverse \(T\) for \(\bar\partial\) on that ball. Its sup norm
on bounded data is at most \(Cr\) by integration of the kernel. Thus \(G=I_n-T(AG)\) has a continuous
solution by contraction, arbitrarily close to the identity for small \(r\). Interior elliptic regularity
first gives \(G\in W^{1,4}\) locally, then \(G\in W^{2,4}\) since \(AG\in W^{1,4}\) locally. Two such
bases differ by a holomorphic matrix, by the equation and the distributional Cauchy--Riemann criterion.
Oka--Grauert triviality on a disc now gives a single frame there, locally \(W^{2,4}\) in the extended
trivialization. Returning to the original bundle, we obtain a holomorphic frame \(B_*\) on \(\D\),
continuous and \(W^{1,4}\) up to the circle, with boundary values in \(W^{1,2}\) since the correcting
matrices are \(C^1\) there.

Apply Lemma~\ref{lem:frame} to $H=B_*^*hB_*$ on the circle. The resulting $B=B_*U$ is unitary there and
has the same regularity as $B_*$, by the preceding coefficient estimate applied to the derivatives of
$U$.

\subsection{Variations at branch values}
The frame \(B\) defines a holomorphic map \(b:\D\to P\) with continuous \(W^{1,4}\) extension to the
closed disc. In each chart this is just the lift together with its frame modulo the finite chart group.
Its projection is the original disc. Apply Forstneri\v{c}'s graph theorem \cite[Theorem 1.2]{For} to the
projection \(\C\times P\to\C\) and the section \(z\mapsto(z,b(z))\). The base domain has smooth strongly
pseudoconvex boundary. This gives a Stein neighborhood of the closed graph with fiberwise holomorphic
coordinates \(s=\phi_z(y)\), inverse \(y=\psi_z(s)\). We have trivialized the coordinate bundle on a
slightly larger disc by Oka--Grauert.

Over the Stein neighborhood the surjection \(\theta\) on the vertical tangent bundle has a holomorphic
right inverse by Cartan's theorem B applied to its kernel. In the fiber coordinates write the right
inverse as \(J(z,s):\C^n\to\C^{n+n^2}\). For any finite collection of vector functions \(w_j\)
holomorphic past the circle, set \(s(z)=\phi_z(b(z))\) and
\[
 b_t(z)=\psi_z\left(s(z)+J(z,s(z))\sum_j t_j w_j(z)\right),
 \qquad f_t=\pi\circ b_t .                                         \tag{15}\label{eq:framevar}
\]
Here \(\pi:P\to X\) denotes the frame projection. Compactness gives a common small parameter ball around zero.

Locally in \(z\) and \(t\) the family lifts to the frame bundle of a chart by the ordinary covering
\({\rm Fr}(TU)\to {\rm Fr}(TU)/G\). These lifts are jointly holomorphic on the interior, and \(C^2\) in
parameters into \(W^{1,4}\) up to the boundary by the product rule. Their projections to the
uniformizing balls compare by chart changes. The solder form gives
\[
                   \left.\partial_{t_j} f_t\right|_{0}=B w_j
\]
in the corresponding uniformizing coordinates. Thus the full tangent space upstairs is available even
when differentiation on the quotient loses rank. Small variations still meet the free locus, which is
open. Vanishing of a parameter function to order \(d\) at a node preserves the chart Taylor coefficients
of order below \(d\) there, for every small value of that parameter.

The construction also applies to an initial disc already lifted to \(P\) and holomorphic beyond the
closed disc. In that case use the graph chart on a larger disc, with the given frame in place of \(B\).
Unitarity is used only for boundary estimates.

\subsection{Moving the marks}
\begin{proof}[Proof of Theorem~\ref{th:orb}]
Fix a holomorphic map past the closed disc into \(P\), with projection \(f_*\), and finitely many
distinct marks \(b_i\in\D\) with orders \(d_i-1\). Include \(0\) as a mark with free value. For each
\(\epsilon\) there is a disc extending past the circle with the same lifted jets and \(h_\epsilon\)-area
at most a common \(C\).

Apply the preceding construction and perturb by the parameter function \(u\prod_i(z-b_i)^{d_i}\), with
\(u\) in a fixed small ball of \(\C^n\). Let \(f_u\) be the projected maps. They retain the required
lifted jets and range in a fixed compact part of \(X\). Bound their areas by testing on a slightly
larger disc with a smooth nonnegative cutoff \(\chi\) equal to one near the closed unit disc. The
\(h_0\) contribution is bounded by smoothness. The contribution of the potential after integration by
parts equals
\[
                  \int (\varphi_\epsilon\circ f_u)\,D\chi\dd .
\]
The support of \(D\chi\) stays away from the marks. At \(u=0\) the parameter derivative in each lift is
an isomorphism there by \eqref{eq:framevar}. On finitely many such chart neighborhoods and a
sufficiently small uniform parameter ball we have injective lifted parameter maps with uniformly bounded
inverse Jacobians. This follows from the inverse function theorem with the source point as an additional
parameter. Fubini and the uniform \(L^1\) bound for the potentials in those finite charts bound the mean
absolute contribution. Some \(u\) therefore works for each metric.

Use \eqref{eq:10} in the chosen lifts and maximize \eqref{eq:11} with the constants of
Section~\ref{sec:6}. The free mark ensures that the limit is generically free. Radial contraction
preserves the prescribed lifted jets and gives \eqref{eq:12}. On overlaps the energies, their Levi forms
and $\log\det(B^*hB)$ computed in the frame agree. Thus \eqref{eq:4}--\eqref{eq:9} hold for the lifted
variations. The vector $v=B^{-1}zg'$ is a single Hardy vector because the frame and the derivative use
the same transition maps.

Choose local lifts at the marked values satisfying \eqref{eq:10}. Continue the lifts of the variation
through these representatives by the ordinary covering of the frame chart. Each right-hand germ retains
its chosen chart translate. Take \eqref{eq:framevar} with parameter space \(\mathcal W\). We can vary
\(\la\) as \(\la_0(1+t)\) for complex \(t\) near zero, correcting the disc holomorphically in these
parameters to keep \eqref{eq:10}. In fact take the differences of Taylor coefficients in the fixed
uniformizing charts at the moving points \(a_i/(1+t)\). Their differential in the disc parameters is
evaluation of jets of \(B\mathcal W\) at \(a_i\), an isomorphism by Section~\ref{sec:4} and holomorphic
invertibility of the frame. Apply the holomorphic implicit function theorem.

The comparison with the germs $g((1+t)z)$ in Section~\ref{sec:7} works in these chart representatives.
It gives precisely the projection $w$ of $v$ and the inequality \eqref{eq:13}. The shifts by $I$
preserve the lifted jets to all required orders by \eqref{eq:framevar}. The trace argument therefore
excludes an interior maximum for the same choice of $m,c,\eps,\delta$. This gives
Proposition~\ref{prop:dilate} for the projected initial map with its specified lifted jets.

For arbitrary data first lift the germs further to $P$ by choosing local frames. Choose one additional
distinct source point $u_0\in\Omega$ and a free value outside the analytic subset to be avoided. Apply
the analytic arc construction of Section~\ref{sec:8} to $P$, centering the Riemann map at the auxiliary
point of the arc so that $b_0=0$. The initial disc into $P$ is holomorphic past the circle. Enlarge its
projection by the preceding argument and compose with the Hermite polynomial of Section~\ref{sec:8}, now
including $u_0$. We may take the polynomial nonconstant by adding a multiple of the polynomial vanishing
to the prescribed orders.

On a slightly larger closed disc apply the frame and graph construction above to this map, with a
parameter \(v\in\C^n\) multiplied by \(\prod_i(z-u_i)^{d_i}\). The lifted derivative in \(v\) is this
scalar times a matrix invertible at \(v=0\) everywhere by \eqref{eq:framevar}, even at the marks after
factoring. Compactness preserves invertibility of the matrix for small \(v\). Off the marks the lifted
evaluations are submersions. The incidence with the inverse image of the forbidden set thus has complex
dimension at most \(1+n-2\), since finite quotient maps preserve dimension. Delete the marked parameters
from the incidence, since only avoidance off the marks is required. Projection to parameter space has
measure zero by stratification and Sard's theorem, using countably many local charts. Thus a
sufficiently small parameter preserves the marked lifts and avoids the forbidden set everywhere else.

Apply the two-point and first-jet tests of Section~\ref{sec:14} to these discs. The first test gives
both distances, and the second gives vanishing in every specified lifted tangent direction.
\end{proof}

These discs hit the free locus even when all prescribed values have stabilizers. If the nonfree locus
has codimension at least two, include it in the forbidden set for jets centered in the free locus. There
the maps are ordinary holomorphic discs. A smooth resolution of the underlying space which is an
isomorphism over this free locus has zero ordinary Kobayashi pseudodistance. Indeed the distance is zero
on the dense open set by holomorphic contraction, and local coordinate balls and the triangle inequality
give continuity.

\section{Divisible ramification}\label{sec:root}

Let \(Y\) be a connected compact Kähler manifold. Let
\[
    \Delta=E+\sum_{i=1}^s (1-1/m_i)D_i,\qquad m_i\in\mathbb Z,\quad m_i\ge2 ,
\]
with distinct smooth components and simple normal crossings, and \(E\) reduced. Suppose
\(-(K_Y+\Delta)\) is nef. A disc in \(Y\setminus E\) whose image is not contained in \(\bigcup_i D_i\)
is divisible if every intersection order with \(D_i\) is divisible by \(m_i\). This applies separately
even at crossings. For a minimum-contact disc we require instead that each positive order of
intersection with $D_i$ be at least $m_i$.

\begin{cor}\label{cor:contact}
On \(Y\setminus E\), both the divisible and the minimum-contact orbifold Kobayashi pseudodistances
vanish. At any finite list of source points one may simultaneously prescribe any finite jets in the
local root coordinates, on any bounded disc. In particular one may prescribe positive contact orders
divisible by the respective \(m_i\), including simultaneous contacts with different components through
the chosen values. Additional contacts are allowed and remain divisible.
\end{cor}
\begin{proof}
In coordinates where the \(D_i\) present are coordinate hyperplanes take the charts \(z_i=u_i^{m_i}\) in
those directions, retaining the other coordinates, with independent groups of roots of unity acting.
Defining functions differ by units, which have roots on small balls. This defines the effective root
orbifold \(\bar X\) over \(Y\). The Jacobian gives \(K_{\bar X}^{\rm orb}+E=\pi^*(K_Y+\Delta)\) as
rational classes. A holomorphic function on a simply connected disc, not identically zero, admits an
\(m\)-th root precisely when all its zero orders are divisible by \(m\). Thus local lifts encode exactly
divisibility.

The orbifold is Kähler. Add to a pulled-back Kähler form a sufficiently small positive multiple of the
complex Hessian of \(\sum_i\|s_i\|^{2/m_i}\), where \(s_i\) defines \(D_i\) with a smooth line metric.
Each summand is the smooth squared norm of a root section upstairs. Its Hessian is the square of the
covariant derivative minus its squared norm times the pulled-back curvature divided by \(m_i\). Half the
pulled-back Kähler form absorbs the curvature errors, and the squares supply the missing normal
directions. The resulting form dominates half the pullback, so ordinary nefness implies (N).

Apply Theorem~\ref{th:orb} with an extra marked value off the root divisors. Minimum-contact discs
include the divisible ones. A contact of exact order \(m_i a\) is forced by a root jet whose first
nonzero coefficient has degree \(a\). For the two conventions on contact orders see Campana
\cite[Section 12.3]{Cam} and Campana and Winkelmann \cite{CW}.
\end{proof}

As an example of Corollary~\ref{cor:contact}, on $\mathbb P^2$ take a smooth sextic $D$ with index two and no omitted divisor. Then
$K_{\mathbb P^2}+\frac12D$ is linearly equivalent to zero over $\mathbb Q$. At any prescribed finite set
of source points one can specify the points of $D$ to be hit and any positive even orders of contact
there. Every additional intersection also has even order. This follows by prescribing the leading terms
of the local square roots of defining equations of $D$.

\section{Vanishing through singular fibrations}\label{sec:fib}
Let \(Y,\Delta\) be as in Section~\ref{sec:root}. Write \(Y^o=Y\setminus E\). Consider a proper
surjective holomorphic map
\[
                           p:M\longrightarrow Y^o
\]
of connected complex manifolds with \(M\) Kähler. Off a proper closed analytic subset \(T\) containing
all the \(D_i\cap Y^o\), suppose that the map is smooth with connected fibers having semiample
anticanonical bundle. This means that some positive tensor power on the fiber is generated by its
sections. The power may depend on the fiber.

Over each prime divisor \(D\) of \(Y^o\) choose a component of \(p^*D\) dominating \(D\), of
multiplicity \(e_D\). Require \(e_D=1\) outside the list \(D_i\) and \(e_{D_i}\mid m_i\) on the list,
abbreviating restricted divisors. Only the divisorial components of \(T\) need checking. In particular
one can take the minimum multiplicity among dominating components as the root index when the resulting
pair has the prescribed crossings and nefness. No condition is imposed on the fibers over sets of
codimension at least two.

\begin{theorem}[Fibrations]\label{th:fibration}
The ordinary Kobayashi pseudodistance on \(M\) vanishes. Every finite list of curve jets centered in
\(M\setminus p^{-1}(T)\) can be realized on a neighborhood of any prescribed bounded closed disc
containing the source points. On this open set the infinitesimal pseudometric vanishes.

If, in addition, every divisor \(p^*D_i\) is divisible by \(m_i\) as a divisor on \(M\), the
interpolation assertion holds at \emph{all} points of \(M\), including critical points, as does
infinitesimal vanishing. This extra hypothesis is automatic for the empty list. The stronger condition
counts all components, including those mapping to smaller subsets of \(D_i\).

One can put any finite number of further proper surjective maps with the same general fiber hypotheses
above \(M\), requiring a multiplicity-one component over each prime divisor at each further stage.
Vanishing of the distance persists. When interpolation holds everywhere at the bottom it persists
everywhere as well.
\end{theorem}

At a multiple fiber, one divisorial component of the correct multiplicity supplies a local lift of the
base disc near general points of the divisor. A prescribed point of the total space may lie on a
different component. This is why the second assertion uses divisibility of the full pullback. The
analytic step in both arguments is the section theorem proved in Appendix~\ref{ap:sections}.

\subsection{From local lifts to one disc}

\begin{lem}\label{lem:lift}
For a map \(p:M\to S\) with the properness, Kähler and smooth general fiber hypotheses of
Theorem~\ref{th:fibration}, let \(\gamma\) be a holomorphic map on a neighborhood of a closed round disc
to \(S\), generically outside \(T\). Suppose \(\gamma\) admits a local holomorphic lift at every
parameter of the closed disc. Then there is a lift on a neighborhood of the closed disc matching any
finite orders of any chosen local lifts at finitely many distinct parameters.
\end{lem}
\begin{proof}
Take a slightly larger disc with no new points over \(T\). In its product with \(M\), take the reduced
component of the fiber product dominating the disc. It is unique by smoothness and connectedness over
the complement of the finitely many bad parameters. Use embedded resolution by smooth blowups \cite{BM},
unchanged over that complement. It suffices to work over a relatively compact smaller neighborhood of
the closed disc, where the part being resolved is compact over compact sets. The result is Kähler there.
At each blowup add to the pulled-back Kähler form a small multiple of the curvature of the negative
exceptional line, chosen positive on projective fibers. It supplies positivity along the kernel of the
differential, and compactness gives a uniform choice near the compact set in question.

Each prescribed local lift defines a curve in the dominating component by continuity. It lifts through
every blowup since the pulled-back center ideal on a smooth curve germ is nonzero and principal. The
resulting section germs provide the inputs of Theorem~\ref{th:section}, and matching their jets before
projection suffices. In relative dimension zero the resolved curve has degree one over the disc and is
isomorphic to it. This proves the stated consequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fibration}]
Write $S=Y^o$. In the setting of the theorem, off a closed analytic subset \(Z\subset T\) of codimension
at least two, every disc generically outside \(T\) satisfying the root conditions has local lifts
everywhere it avoids \(Z\). Remove all lower dimensional components, intersections and singular loci of
the divisorial components. At a general point of each remaining divisor there is a point upstairs where
\(p\) has local form
\[
                 (x_1,\ldots,x_h)\longmapsto
                      (x_1^{e_D},x_2,\ldots,x_{\dim S}).
\]
In fact, on the chosen component use a smooth point away from the remaining pullback components where
the tangential map to the divisor has full rank. The normal defining function is a unit times
\(x_1^{e_D}\), and one can absorb the unit by taking a local root. The remaining coordinates come from
the tangential map. An \(e_D\)-th root along the source exists by divisibility.

To justify the uniform choice of \(Z\), resolve each chosen component and map it properly to the divisor
\(D\). The locus to be discarded upstairs lies in a proper analytic subset, using the singular and
crossing sets, the exceptional locus and the rank condition for the map to the ambient base. It is
proper by generic rank. For \(r=\dim M-\dim S\) every fiber on the resolved component has dimension at
least \(r\), and on the discarded subset the general fiber has dimension at most \(r-1\), including the
empty case. The proper fiber dimension theorem puts the exceptional base values in a proper analytic
subset of \(D\). These exclusions are locally finite.

\emph{Preserving jets at critical points.}
Choose the prescribed curve germs upstairs, centered over \(S\setminus T\) for the first assertion,
anywhere for the divisibility assertion. We can arrange that they project generically outside \(T\), by
changing only coefficients of higher order. Indeed we can move the value at a nearby nonzero parameter
over an open set by adding a sufficiently high power times a small vector in coordinates. The projected
germs lift to the root charts. This is immediate off \(T\). In the second case each pulled-back defining
function is locally an \(m_i\)-th power times a unit by the divisor hypothesis and local factoriality.
Units have local roots.

Let \(a(t)\) be one chosen germ, centered at source coordinate zero, and \(k\) its required order. Since
\(dp\) has full rank generically along it, a nonzero maximal minor and the adjugate give a holomorphic
matrix \(B(t)\) and \(d\ge0\) with \(dp(a(t))B(t)=t^d I\). Take \(l>\max(k,d)\). Taylor expansion gives
\[
 p(a(t)+t^l B(t)w)=p(a(t))+t^{l+d}
                         \big(w+t^{l-d}H(t,w)\big)
\]
in coordinates, with \(H\) holomorphic near \(t=0\) for any finite \(w\). Any new base germ agreeing
through order \(l+d-1\) therefore lifts through the requested jet. Divide the difference by \(t^{l+d}\)
and apply the implicit function theorem at the resulting constant term, where the derivative in \(w\) is
the identity. No smallness of the higher coefficients is required.

Apply Theorem~\ref{th:orb} with the lifted base jets to these higher orders, and add a mark off \(T\).
After projection the same orders still agree. We may avoid \(Z\) away from the marks even if some marked
values lie in \(Z\). Thus at the marks the correction above gives local lifts, and elsewhere the local
normal form supplies them. Lemma~\ref{lem:lift} now realizes all the required jets upstairs.

The interpolation statement over the good open set gives zero pseudodistance there for the ambient
metric by the two-point test of Section~\ref{sec:14}. Continuity on the connected smooth total space
extends this to every pair. The single-jet test gives the asserted infinitesimal vanishing. No
continuity assertion for the infinitesimal pseudometric across critical fibers is needed.

In the next stage take as base the preceding total space, with no root divisors. Finite jets centered in
its good open set can be interpolated on every bounded disc, with the map taking values anywhere in that
total space. The avoidance argument applies on an ordinary smooth manifold to any such map on a
neighborhood of the closed disc. Thus the proof repeats for jets centered over the intersection of the
preceding good open set and the new smooth general fiber locus. This intersection is dense and open, and
so is its inverse image by dominance and the identity theorem. If all centers were allowed before, the
proof with the critical jet correction allows all centers again.
\end{proof}

\subsection{Bimeromorphic invariance}
\begin{prop}
The property of arbitrary finite jet interpolation on neighborhoods of all closed discs is invariant
under proper bimeromorphic morphisms between connected complex manifolds.
\end{prop}
\begin{proof}
Write \(p:M\to S\) for such a morphism and use \(T\) containing the exceptional image, with \(p\) an
isomorphism off \(T\).

Every curve germ meeting \(S\setminus T\) generically lifts uniquely. Take the dominating component of
its proper fiber product over a small disc and normalize. This is a proper map of smooth curves of
degree one, hence an isomorphism. The same argument holds on a neighborhood of a closed disc. If the
property holds upstairs, perturb each requested germ downstairs beyond the specified order to meet
\(S\setminus T\) generically. Lift, interpolate and project. Conversely, perturb the requested germs
upstairs beyond the specified orders to meet \(p^{-1}(S\setminus T)\) generically. Interpolate their
projections to the higher orders of the critical point argument above, adding a free mark off \(T\). The
resulting disc lifts uniquely, and its local lifts at the marks have the prescribed jets by the
correction formula and uniqueness. This proves both directions. A common smooth resolution gives the
corresponding assertion for bimeromorphic compact complex manifolds.
\end{proof}

For a concrete instance, blow up $\mathbb P^2$ at ten distinct points. Its anticanonical class has
square $9-10=-1$, so it cannot be nef. The proposition and Theorem~\ref{th:jets} give finite
interpolation at every center, including points of the exceptional curves.

All the assertions above concern a prescribed finite disc. There is no approximation estimate on a
previously constructed disc. In particular these arguments do not imply the Oka property or the full
equivalence between vanishing and specialness.

\appendix
\section{Interpolation of sections through singular fibers}\label{ap:sections}
\numberwithin{equation}{section}
\setcounter{equation}{0}

We work over a plane disc $D$ with coordinate $t$ and use $n$ for the dimension of the fibers.
The analytic estimates in Sections~\ref{ap:3} and~\ref{ap:6} control the negative Fourier modes
and the Green energy, respectively.

\begin{theorem}[Sections]\label{th:section} Let $\pi:M\to D$ be proper and surjective, from a connected
smooth Kähler manifold to a plane disc. Suppose the general fibers are smooth and connected, and
$-K_{M_t}$ is semiample for very general $t$ (outside a countable set suffices). Given a compact closed
subdisc and finite jets of local sections over finitely many of its points, suppose that a local
holomorphic section exists at each remaining critical value on that closed subdisc. Then a section
realizing all the jets exists on a neighborhood of the closed subdisc.
\end{theorem}

If \(n=0\), the normal source curve has degree one over the disc and the assertion follows. Assume
\(n>0\). A section lies in the submersion locus by the chain rule. This remains true for a locally
uniform limit satisfying the section identity.

The difficulty is that the projection of the entire disc is fixed. We need a boundary estimate with an
infinite sequence of prescribed Fourier coefficients. Its proof uses an extremal \(L^p\) correction and
an analytic frame for the kernel of a row of Hardy functions. We first construct the metric needed near
the circles of enlargement.
\subsection{A relative linear system}\label{ap:1}

Work over a slightly larger relatively compact disc. The critical values are discrete by properness,
generic smoothness and the proper mapping theorem. Shrink the enlargement so no extra critical values
occur. Write $L=(K_M\otimes\pi^*K_D^{-1})^{-1}$. For each integer $l>0$ the direct image sheaf
$F_l=\pi_* L^l$ is coherent by Grauert's theorem \cite{Grauert} and locally free on the base disc by
torsion freeness. Outside a discrete subset of the smooth base its fibers give the complete section
spaces by generic cohomology and base change. Remove the countable union of these exceptional sets. At a
remaining point of semiampleness there is some $l$ for which the evaluation $\pi^* F_l\to L^l$ is
surjective throughout that fiber. The image under $\pi$ of the support of its cokernel is a proper
analytic subset of the entire disc, hence discrete. Fix this $l$. The bundle $F_l$ on a disc is trivial,
so we have finitely many holomorphic sections $\alpha_j$ of $L^l$ generating away from those exceptional
fibers. Equivalently one may use Cartan A and compactness on a relatively compact enlargement. After the
choice of $l$ the exceptional values in the compact range are finite.

Choose a slightly larger closed disc with no new critical or exceptional values. Include every such
value in the original closed disc among the marks, prescribing at least the value of a local section. At
evaluation-exceptional values which are regular, local sections exist by submersion. The subsequent
changes of base coordinate are univalent. The relative anticanonical sections restrict under those
changes using the natural relative canonical identification.

\subsection{A metric on an annulus}\label{ap:2}
We will extend a section from a neighborhood of a closed radius-\(r_0\) disc to the open radius-\(R\)
disc in a suitable coordinate. Fix \(0<s<r_0<R\), with every mark strictly inside radius \(s\) and all
constructions defined a little beyond radius \(R\). This choice of coordinate and radii is explained in
Section~\ref{ap:9}. The metric below can be chosen afresh for each enlargement.

For this enlargement require that all these exceptional and critical values lie strictly inside $|t|<s$.
On a slightly wider smooth annular collar of $s\le |t|\le R$ the sections generate. In vertical
coordinates write
\[
 \alpha_j=a_j(\partial_{y_1}\wedge\cdots\wedge\partial_{y_n})^{\otimes l}.
\]
Prescribe the fiber volume density $(\sum |a_j|^2)^{-1/l}$, rescaled by a smooth positive function of
$t$ to have the mass of the existing Kähler class. It transforms as a density since the sections are
anticanonical. Yau's prescribed volume theorem \cite{Yau} gives in each fiber class a metric with this
volume, depending smoothly on $t$ as detailed below. Multiply its normalized potentials by a smooth base
cutoff supported in the wider collar and equal to one near the closed annulus. Add the complex Hessian
to the starting Kähler form, then add a large positive Euclidean base term. In vertical directions the
cutoff gives a convex combination of positive metrics. Compactness on the support and the unchanged
Kähler form near singular fibers ensure global positivity. Thus the metric on the collar satisfies
\[
             \log\sum_j|\alpha_j|^2_{(\det h_v)^l}=u(t)
\]
for a smooth \textbf{base} function $u$.

For smooth dependence, identify nearby fibers differentiably by the proper submersion theorem. Normalize
the potentials to have zero mean in the initial fiber metric. The linearization of the logarithmic
volume equation on functions modulo constants is the Laplacian of the solution modulo constants. It is
an isomorphism from two derivatives higher in Hölder spaces by elliptic theory on the compact connected
fiber. The implicit function theorem, uniqueness, and regularity in each order give smooth dependence.
The omitted constant in the volume equation is forced by matching masses.

Write \(h\) for the resulting Kähler metric and \(h_v\) for its vertical part on the submersion locus.
The volume normalization supplies a bound on the trace of a boundary connection in Section~\ref{ap:7}.
It is important that the sections used to define the volume on the annulus are holomorphic over the
interior as well. They need not generate there.
\subsubsection*{Boundary notation}

Write $\langle F\rangle$ for the normalized integral on the circle, $D=-i\partial_\theta$ and $\mathcal
D(q)=\langle\bar q Dq\rangle$ for scalar Hardy functions. Put $P_-$ for projection onto strictly
negative Fourier modes. Hardy $H^2$ always means nonnegative modes. All boundary $W^{1,2}$ functions
below are continuous. For a Hermitian matrix $C$ on the circle define
\[
 T_C(u)=\langle u^*Du+u^*Cu\rangle .
\]

\subsection{The boundary estimate}\label{ap:3}

For background on extremal Hardy approximation of rational functions see Bessonov \cite[Theorem 1]{Bes}.
We give the vector argument and the boundary form estimate directly.

\begin{lem}\label{lem:hardy}
Let $C$ be an $n\times n$ Hermitian $L^2$ matrix with $\operatorname{tr} C\le L$ almost everywhere, and
let $\sigma\ge0$ have $\|\sigma\|_2\le L$, where $L\ge1$. Suppose
\begin{equation}\label{eq:ap1}
T_C(w)\ge-\langle\sigma |w|^2\rangle
                 \quad (w\in H^2\cap W^{1,2}).
\end{equation}
For every $W^{1,2}$ vector $\gamma=P_-\gamma$ and constant $L_1\ge0$,
\begin{equation}\label{eq:ap2}
\inf_{u\in W^{1,2},\ P_-u=\gamma}
       \big(T_C(u)+L_1\|u\|_4^2\big)\le C_*(n,L,L_1)\|\gamma\|_2^2 .
\end{equation}
In particular the constant does not depend on $\|C\|_2$ or on the number of negative modes.
\end{lem}

\begin{proof}
Choose an even integer $p>\max(n,4)$. Start with $\gamma$ a nonzero negative trigonometric polynomial of
order $N$. Minimize $\|f\|_p$ with $P_-f=\gamma$. This is a nonempty weakly closed affine constraint in
a reflexive space, so the minimum exists. The Euler equation tested against holomorphic polynomials
gives the Hardy row $A=|f|^{p-2} f^*$ with zero constant coefficient and exponent $p/(p-1)$. It also
gives
\begin{equation}\label{eq:ap3}
\|f\|_p^p=\langle A\gamma\rangle
                      \le \|\gamma\|_2\|f\|_{2p-2}^{p-1}
\end{equation}
once boundedness is established below. The equality follows by approximation of $f-\gamma$ in $H^p$.

Let $q$ be outer with modulus $|f|$. It exists since a nonzero component of $A$ has integrable logarithm
of the modulus and $|A|=|f|^{p-1}$. By scalar Hardy factorization each component of $\alpha=A/q^{p-1}$
is bounded analytic, and $\alpha\alpha^*=1$ on the boundary. The exact boundary identity
\[
             f q^{(p-2)/2}= (\alpha q^{p/2})^*
\]
implies that the row $P=\alpha q^{p/2}$ is a polynomial of degree at most $N$, since the left side has
no mode below $-N$ and both sides lie in $L^2$. Consequently $|f|=|P|^{2/p}$ is bounded. The outer
factor $Q=q^{p/2}$, up to phase, is the scalar Fejér--Riesz polynomial of $PP^*$ without zeros in the
open disc. Each boundary zero of $Q$ cancels in $\alpha=P/Q$ by boundedness. Thus $\alpha$ is rational
and holomorphic past the circle.

We require an analytic $n\times(n-1)$ matrix $\Theta$ with orthonormal boundary columns spanning $\ker\alpha$ and
\begin{equation}\label{eq:ap4}
\operatorname{tr}(\Theta^*D\Theta)\le (D\alpha)\alpha^*
                 \quad\text{on the circle}.
\end{equation}
Divide the polynomial row $P$ by the greatest common divisor of its components. By the Euclidean
algorithm its kernel has a polynomial basis of everywhere full rank, given by the last columns of a
unimodular matrix reducing the row to $(1,0,\ldots,0)$. Orthonormalize these columns on the circle by a
holomorphic invertible matrix continuous and $W^{1,2}$ up to the boundary, as in Lemma~\ref{lem:frame}
applied to their Gram matrix. The row $a$ of signed maximal minors of the resulting $\Theta$ has norm
one on the circle, has no common zero on the closed disc and annihilates $\Theta$. Thus $\alpha=B a$
with a scalar holomorphic function of unit boundary modulus, continuous to the boundary, hence a finite
Blaschke product times a constant. Differentiating the column wedge on the circle gives
$(Da)a^*=\operatorname{tr}(\Theta^*D\Theta)$. The angular derivative $(DB)\bar B$ is nonnegative,
proving \eqref{eq:ap4}. For $n=1$ use the empty frame and $a=1$.

\par\medskip\noindent\emph{Controlling the cost of the correction.}

To remove boundary zeros factor $Q=Q_0 Q_b$ where $Q_b$ is the product of the factors vanishing on the
circle and $Q_0$ has no zeros on the closed disc. Choose
\[
         q_r^{p/2}=Q_0(z) Q_b(rz),\qquad
         f_r=\alpha^*\bar q_r^{\,p/2}/q_r^{(p-2)/2},\qquad 0<r<1 .
\]
Use the branch converging to $q$. Now $\alpha q_r^{p/2}$ is polynomial of degree at most $N$ by the
cancellation just proved. Thus each $f_r$ has negative modes of order at most $N$. These smooth
functions converge to $f$ almost everywhere and in every finite $L^s$, by bounded convergence. Their
negative projections converge to $\gamma$ in $W^{1,2}$ by finite dimensionality.

The boundary phase of the scalar multiplying $\alpha^*$ is $-(p-1)\arg q_r$. Hence
\[
 \langle f_r^*Df_r\rangle
   =-(p-1)\mathcal D(q_r)-\langle |q_r|^2(D\alpha)\alpha^*\rangle .
\]
Apply \eqref{eq:ap1} to the columns of $q_r\Theta$. Their summed $D$ term is
$(n-1)\mathcal D(q_r)+\langle |q_r|^2\operatorname{tr}(\Theta^*D\Theta)\rangle$.
Since $\Theta\Theta^*=1-\alpha^*\alpha$, addition using \eqref{eq:ap4} gives
\begin{equation}\label{eq:ap5}
T_C(f_r)\le -(p-n)\mathcal D(q_r)+
       \langle(\operatorname{tr}C+(n-1)\sigma)|q_r|^2\rangle .
\end{equation}
Add $L_1\|f_r\|_4^2$ to \eqref{eq:ap5} and correct $f_r$ by $\gamma-P_-f_r$. The change tends to zero for fixed $C$ by the
$W^{1,2}$ convergence of the correction, moving $D$ onto that correction in cross terms. Lower
semicontinuity of $\mathcal D$ now bounds the infimum in \eqref{eq:ap2} by
\begin{equation}\label{eq:ap6}
-(p-n)\mathcal D(q)+(nL+L_1)\|q\|_4^2 .
\end{equation}
Here $\mathcal D(q)$ is finite. Indeed $q$ is a finite product of smooth factors and fractional powers
with positive exponent at finitely many boundary zeros, so its area Dirichlet integral is finite by
local integration.

Put $E=\mathcal D(q)+\|q\|_2^2$ and $b=\|\gamma\|_2$. The Sobolev embedding on the circle gives
$\|q\|_{2p-2}\le C_p\sqrt E$. By \eqref{eq:ap3},
\[
       \|q\|_2^2\le\|q\|_4^2\le\|q\|_p^2
            \le C_p b^{2/p} E^{(p-1)/p}.
\]
Substitution and Young's inequality absorb all positive terms in \eqref{eq:ap6} at a cost
$O_{n,L,L_1}(b^2)$. To pass to general $\gamma\in W^{1,2}$ take Fourier truncations $\gamma_j$. Their
$L^p$ norms are bounded, so the minimizers have uniformly bounded $L^p$ norms by taking $\gamma_j$
itself as competitor. For each $j$ choose the approximation and correction above with error $\le1/j$ and
$L^p$ norm at most $1+\|\gamma_j\|_p$. Finally add $\gamma-\gamma_j$, tending to zero in $W^{1,2}$. The
cross terms tend to zero as before with $C$ fixed. The case $\gamma=0$ is immediate. This proves
\eqref{eq:ap2}.
\end{proof}

\subsection{Enlarging a section}\label{ap:5}

Use base coordinate $t$ centered at zero and radii $0<s<r_0<R$ in the domain. Suppose there is a section
holomorphic near the closed disc of radius $r_0$ with the requested jets at fixed $b_j$, of orders
$d_j-1$, all $|b_j|<s$. We prove existence of a section on $|t|<R$ realizing these same jets. We only
need sufficiently large integer $m$ depending on the metric, radii and marks. We make precise below that
its choice is independent of the extremal section.

For $g:\mathbb D\to M$ with $\pi g(z)=\lambda z$ and $s\le|\lambda|\le R$ require that the induced
section $t\mapsto g(t/\lambda)$ satisfy the jets. Set $a_g=|g'|_h^2$ and $d\nu=dx\,dy/\pi$. With
$G(z,w)=\log|(1-z\bar w)/(z-w)|^2$ set
\[
   A(g)=\int a_g\,d\nu,\qquad Q(g)=\iint G(z,w)a_g(z)a_g(w)\,d\nu(z)d\nu(w).
\]
Maximize
\begin{equation}\label{eq:ap7}
P-c A(g)-\delta Q(g),\qquad P=|\lambda|^{2m}.
\end{equation}
After choosing $m$, choose $c>0$ small enough that the initial section at $\lambda=r_0$ achieves a value
above $s^{2m}$ for all sufficiently small $\delta>0$. We will decrease $\delta$ once more before
maximizing. The compactness proof of Section~\ref{sec:1} applies without change since all images lie in
the compact preimage of $|t|\le R$. Bounded $Q$ makes local area uniformly small on small balls, and the
small-area derivative estimate there gives locally smooth subsequential convergence. Fatou and
preservation of the jets give a maximizer. It has $|\lambda|>s$.

Suppose $|\lambda|<R$. Radial contraction of the maximizer with parameter $r\lambda$ preserves
constraints and decreases $Q$ as in Section~\ref{sec:1}. Hence
\begin{equation}\label{eq:ap8}
c\int_{r<|z|<1}a_g\,d\nu\le (1-r^{2m})P
                  \quad (s/|\lambda|\le r<1).
\end{equation}
The boundary estimate of Lemma~\ref{lem:bound} gives a continuous extension and $W^{1,2}$ boundary
trace. The resulting section of $\pi$ admits holomorphic fiber coordinates $y=\psi_t(u)$ around its
closed graph by Forstneri\v{c}'s theorem \cite[Theorem 1.2]{For} and triviality of bundles over a
slightly enlarged round disc. In these coordinates put $g(z)=\psi_{\lambda z}(a(z))$. Then $a$ has
derivative in $H^2$. On the circle,
\begin{equation}\label{eq:ap9}
\|zg'\|_{L^2(h)}^2\le mP/c
\end{equation}
by dividing \eqref{eq:ap8} by $1-r^2$ and taking radial limits in the coordinates. There is a vertical
holomorphic frame $B=d_u\psi\,U$ unitary on the circle, with $U$ invertible on the closed disc and
$W^{1,2}$ on the circle by Lemma~\ref{lem:frame}. In these statements $d_u\psi$ is evaluated along the
graph.

Here Forstneri\v{c}'s theorem is applied to the open submersion locus over a slightly larger base disc.
Every point of the interior graph belongs to that locus by differentiation of the section identity. The
whole boundary lies over the smooth annulus. Even when some interior fibers are singular, the given
graph has a neighborhood in the submersion locus. The projection from that locus is onto the base disc
in question, using the selected local sections at critical values.

\subsection{Two second variations}\label{ap:6}

Write $H_A,H_Q$ for the mixed complex second derivatives along holomorphic variations with derivative
$V$ holomorphic and $W^{1,2}$ on the boundary. The identities of Sections~\ref{sec:2}--\ref{sec:3} apply
to variations formed by changing $a$ by holomorphic functions with boundary $W^{1,2}$ and varying
$\lambda$ holomorphically. Indeed the derivative of each such function is in Hardy $H^2$ and hence in
area $L^4$ by the coefficient estimate there. The variations depend smoothly in area $W^{1,4}$ using
fixed smooth charts, as required for differentiating the energies. With $\nabla$ the Chern connection,
these identities give
\begin{equation}\label{eq:ap10}
\begin{gathered}
 H_A(V)=\left\langle h(-i\nabla_\theta V,V)\right\rangle,\qquad
 H_Q(V)\le 2\left\langle |V|_h^2\,\mu\right\rangle,\\
 \mu(\zeta)=\int_{\mathbb D}\frac{1-|z|^2}{|\zeta-z|^2}\,a_g(z)\,d\nu(z).\end{gathered}
\end{equation}
Here $h$ is linear in its first variable. The first identity follows from integrating
$\partial_z\partial_{\bar z}|V|^2$, using holomorphicity, so that $-i\nabla_\theta V=z\nabla_z V$ on
concentric circles. Pass to the boundary in $L^2$ for first derivatives. The second is the Green
estimate before replacing the harmonic extension of $|V|^2$ by its maximum. Indeed with $F=|V|^2$,
$u=h(V,g')$ and $\partial_z\partial_{\bar z}=\Delta_0$, its half is
\[
 \int (\Delta_0 F)G a_g+\int\overline{\partial_z u}G(\partial_z u)
       \le \int (P_\partial F-F)a_g+\int |u|^2
       \le \int (P_\partial F)a_g ,
\]
where $G$ is the Dirichlet inverse of $-\Delta_0$, $P_\partial$ denotes harmonic extension and
integration uses $d\nu$. The middle estimate follows by integration by parts on $G(\partial_z u)$ with
zero boundary values and Cauchy--Schwarz.

We can arrange
\begin{equation}\label{eq:ap11}
2\delta\|\mu\|_2/c\le 1.
\end{equation}
Indeed the Poisson kernel has circle $L^2$ norm $\le C(1-|z|)^{-1/2}$. The value of \eqref{eq:ap7} at
the initial section exceeds $s^{2m}+\eta$ for fixed $\eta>0$ and all sufficiently small $\delta$, so
every maximizer has $|\lambda|\ge (s^{2m}+\eta)^{1/(2m)}>s$. Thus \eqref{eq:ap8} controls the last
annuli from a uniform radius strictly below one, with mass at most $2mR^{2m}(1-r)/c$. Minkowski and a
geometric sum over dyadic annuli there bound $\|\mu\|_2$ independently of $\delta$, the rest following
from $A\le R^{2m}/c$. This permits the choice \eqref{eq:ap11} before maximizing.

The \(L^2\) estimate on \(\mu\) is needed because the correction in Lemma~\ref{lem:hardy} controls an
\(L^4\) boundary norm together with the boundary quadratic form. Replacing the harmonic extension by its
maximum, as in the finite dimensional case, would lose this estimate. All choices here precede the
maximization, with the initial comparison fixed once \(m,c\) have been chosen.

\subsection{Vertical variations and the trace bound}\label{ap:7}

Let $C$ denote the connection matrix of the orthogonally projected vertical connection $-i\nabla_\theta$
in the frame $B$ on the circle. It is Hermitian $L^2$. If $M_v=B^* h B$, then $C$ equals
$\frac12\partial_r M_v$ at the circle by the Chern connection formula and $M_v=1$ there. Thus
\begin{equation}\label{eq:ap12}
\operatorname{tr} C\le L_0
\end{equation}
uniformly.

To prove \eqref{eq:ap12}, recall the sections of Section~\ref{ap:1} and the metric in
Section~\ref{ap:2}. On an extremal section the entire graph lies in the submersion locus. In its
holomorphic frame write $\alpha_j=A_j(B_1\wedge\cdots\wedge B_n)^{\otimes l}$. The scalar coefficients
are holomorphic inside and continuous up to the circle. On a neighborhood of the circle one has
\[
      l\log\det M_v=u(\lambda z)-\log\sum_j|A_j(z)|^2.
\]
The last logarithm is subharmonic on the entire disc, allowing common zeros there, and equals $u(\lambda
z)$ on the boundary. It is bounded above by the harmonic extension $U_\lambda$ of these boundary values.
Consequently $l\log\det M_v\ge u(\lambda z)-U_\lambda(z)$ near the circle, with equality on it. Taking
outward derivatives gives
\[
               l\,\operatorname{tr} C\le
                    \tfrac12\partial_r(u(\lambda z)-U_\lambda(z)).
\]
For $W^{1,2}$ frames this follows by taking radial difference quotients in $L^2$ and passing to an
almost everywhere convergent subsequence. The right side is uniformly bounded since $u$ is smooth on the
fixed compact collar, as is also seen by summing the differentiated Fourier series of its boundary
values. This is precisely \eqref{eq:ap12}.

Let $I$ be the finite Blaschke product with zeros $b_j/\lambda$ of multiplicities $d_j$. Its angular
derivative $\tau=\bar I D I$ is nonnegative and bounded by a number $T$ depending only on $s$ and the
fixed data. For every analytic $W^{1,2}$ vector $w$ the field $BIw$ preserves the prescribed jets in the
actual variation $a\mapsto a+u UIw$ with scalar complex parameter $u$. Thus \eqref{eq:ap7},
\eqref{eq:ap10} give \eqref{eq:ap1} with $\sigma=\tau+2\delta\mu/c$. In particular $\|\sigma\|_2\le
T+1$. Equations \eqref{eq:ap11} and \eqref{eq:ap12} permit using Lemma~\ref{lem:hardy} with constants
independent of $m,c,\delta$.

Let $H$ be the $h$-orthogonal lift of $\lambda z\,\partial_t$ along the boundary, and write
\[
                   zg'=H+B\beta,\qquad
                   \gamma=P_-(\bar I\beta).
\]
Although $\beta$ is only known in $L^2$, $\gamma$ belongs to $W^{1,2}$. In graph coordinates
\[
 \beta=b_0+U^{-1}za',\qquad
     H+B b_0=\lambda z\,\partial_t\psi_t(a(z))\big|_{t=\lambda z}.
\]
Here $b_0$ is $W^{1,2}$ by smoothness along the compact graph, and $U^{-1}za'$ is Hardy $H^2$. The
negative projection of the latter times $\bar I$ is smooth, being the principal parts of its division by
the finite Blaschke product. By \eqref{eq:ap9},
$\|\gamma\|_2^2\le\|\beta\|_2^2\le mP/c$.

\subsection{The prescribed horizontal variation}\label{ap:8}

For every $u\in W^{1,2}$ with $P_-u=\gamma$ there is an actual holomorphic variation of admissible discs
with $\lambda$ varying as $(1+v)\lambda$, whose field has boundary values
\begin{equation}\label{eq:ap13}
V=H+BIu .
\end{equation}
Indeed $Iu-\beta$ belongs to $I H^2$. Therefore $Iu-b_0$ belongs to $H^2\cap W^{1,2}$. Vary $a$ to first
order by $U(Iu-b_0)$. The resulting field differs from $zg'$ by $B(Iu-\beta)$, vanishing to the required
orders. The local germs $g((1+v)z)$ solve the moving jet constraint, so this is the correct
linearization. To correct the nonlinear equations add vector polynomials of degree less than $\sum d_j$
to the fiber coordinates with coefficients depending holomorphically on $v$. Hermite interpolation at
the moving nodes solves the equations for these coefficients, which vanish through first order in $v$.
Holomorphic dependence and compactness of the graph give a common small parameter disc. This proves
\eqref{eq:ap13}.

The horizontal lift is bounded and $\|\nabla_\theta H\|$ pointwise is at most $C_0(1+|zg'|_h)$ by
compactness and smoothness of the horizontal splitting. For the mixed terms in \eqref{eq:ap10} integrate
the derivative off the vertical field and onto $H$, using metric compatibility. Thus by
\eqref{eq:ap9}--\eqref{eq:ap11}, with constants depending only on the fixed geometric and jet data,
\begin{equation}\label{eq:ap14}
\begin{aligned}
 m^2P/c &\le H_A(V)+(\delta/c)H_Q(V)\\
 &\le T_C(u)+ T\|u\|_2^2+
       C_1(1+\sqrt{mP/c})(1+\|u\|_2)+ C_1(1+\|u\|_4^2)\\
 &\le T_C(u)+L_1\|u\|_4^2+C_2(1+mP/c).
 \end{aligned}
\end{equation}
The first inequality is the complex mixed derivative at the maximum of \eqref{eq:ap7}. Take the infimum
by Lemma~\ref{lem:hardy} using \eqref{eq:ap2}. Since $|d\pi(zg')|=|\lambda|\ge s$ on the boundary and
$d\pi$ has bounded norm, \eqref{eq:ap9} gives $1\le C_3 mP/c$. This yields $m^2P/c\le C_4 mP/c$,
impossible for $m>C_4$. This choice precedes the choices of $c,\delta$ because every constant in
\eqref{eq:ap14} and \eqref{eq:ap2} is uniform under \eqref{eq:ap11}. The maximum therefore has
$|\lambda|=R$, and $t\mapsto g(t/\lambda)$ gives the desired enlargement.

The radial enlargement in Sections~\ref{ap:5}--\ref{ap:8} needs smoothness of the map near each
individual graph and uniform smooth horizontal splitting on the compact annular region where boundaries
lie. If the total space is smooth Kähler and the map merely proper, holomorphic sections still lie in
its submersion locus by differentiating the section identity. The graph and variation arguments
therefore continue to hold provided the base annulus $s\le |t|\le R$ has no critical values and the
uniform trace bound \eqref{eq:ap12} holds for those graphs. Compactness of the ambient preimage remains
sufficient. Critical values in the inner disc affect the verification of \eqref{eq:ap12} and the
existence of a starting section.

\subsection{Starting with the jets and exhausting a disc}\label{ap:9}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:section}]
Take an open round disc $D_1$ containing the requested closed disc strictly in its interior, and still
relatively compact in the given domain and containing no additional critical or evaluation-exceptional
values. A simple real analytic arc in $D_1$ can be made to pass through all marks as interior points.
For example rotate the plane so their real parts are distinct, join them by straight segments as a graph
in that coordinate, extend slightly and smooth it while preserving the nodes and staying in the disc.
Approximate by a polynomial graph with exact values, using fixed interpolation polynomials for the
errors. If there are no marks choose a short segment.

There is a smooth section along the arc agreeing near each node with a local section realizing the jets.
First use the given section germs at all marks, including the bad values. On the intervening closed
regular subintervals the pullback of a smooth proper submersion is smoothly trivial. Connected fibers
permit smooth joins. The resulting compact arc lies in the submersion locus. Approximate this section by
a real analytic one preserving the finite jets. To spell this out, use a real analytic Euclidean
embedding of the total space (Grauert's real analytic embedding theorem, as in Section~\ref{sec:8}).
Near the embedded section the inverse of the map from the Euclidean fiber normal bundle
\[
                   (y,v)\longmapsto(\pi(y),\iota(y)+v),
                  \qquad v\perp d\iota(T_y M_{\pi(y)})
\]
gives a real analytic retraction onto the fiber over the given base point. The inverse exists along the
zero section by the inverse function theorem and a common neighborhood suffices by compactness and
embeddedness. Approximate the Euclidean section in the parameter of the interval by polynomials with all
requested derivatives fixed at each mark, by ordinary smooth polynomial approximation and Hermite
correction. Apply the retraction with the unchanged analytic base parameter. The result has the required
real jets and extends holomorphically to a thin simply connected neighborhood in the complexified
parameter. The analytic base arc extends univalently on a sufficiently thin such neighborhood by
nonvanishing derivative, injectivity on the arc and compactness. The identity theorem ensures the
extended map is a section in the base coordinate. The real jets therefore give exactly the complex jets.

Choose a real analytic Jordan domain $D_0$ around the arc with closure in that neighborhood and in
$D_1$, for instance the image of a thin ellipse. Uniformize the annulus $D_1\setminus\overline{D_0}$ by
a round annulus. Its concentric circles give a continuous nested family of real analytic Jordan domains
$D_x$, $0\le x\le1$, by reflection across the two analytic boundaries. Let $x_*$ be the supremum of
parameters for which the desired section exists near $\overline{D_x}$. The set is nonempty, downward
closed and initially contains a positive interval by compactness. A Riemann map $\eta$ to $D_{x_*}$
extends univalently to a disc of radius $1+\epsilon$ by reflection. Decrease $\epsilon$ so this image
lies within the original base and all marks lie in $\eta((1-\epsilon)\mathbb D)$. We also choose the
extension sufficiently small to introduce no new critical or evaluation-exceptional values. Some $x<x_*$
has $D_x$ containing the closure of that smaller image. Pull the section there back by $\eta$. Apply
Sections~\ref{ap:5}--\ref{ap:8} with the metric of Section~\ref{ap:2} in this coordinate with
$r_0=1-\epsilon$, $R=1+\epsilon/2$ and $s$ chosen between the largest mark radius and $r_0$. This gives
the section near $\overline{D_{x_*}}$ and beyond. Hence $x_*=1$ and the theorem follows.
\end{proof}

\end{document}